\documentclass[11pt,letterpaper]{article}
\usepackage[left=1.06in,right=1.06in,top=1in,bottom=1.08in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx,tikz,microtype}
\usepackage{placeins}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Minimum Areas of Polyominoes with Prescribed Tiling Multiplicities},pdfauthor={Chao Yang and Jian Shen}}
\renewcommand{\arraystretch}{1.1}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}{Proposition}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZp}{\mathbb Z_{>0}}
\newcommand{\tf}{\operatorname{TFN}}
\newcommand{\ta}{\tau^\bullet}
\newcommand{\OO}{\mathsf{O}}
\newcommand{\EE}{\mathsf{E}}
\newcommand{\mup}{\mu_{p^\infty}}

\newcommand{\cp}[3]{\path[draw=black,fill=#3,line width=.22pt] (#1,#2) rectangle ++(1,1);}
\newcommand{\four}[3]{\cp{#1}{#2}{#3}\cp{-#1-1}{#2}{#3}\cp{#1}{-#2-1}{#3}\cp{-#1-1}{-#2-1}{#3}}
\newcommand{\crossfig}[3]{\begin{tikzpicture}[x=#1,y=#1]
\ifnum#2>0
\pgfmathtruncatemacro{\lastcell}{#2-1}
\foreach \a in {0,...,\lastcell}{\four{\a}{0}{black!9}\four{0}{\a}{black!9}}
\fi
\foreach \a/\b in {#3}{\four{\a}{\b}{black!55}\four{\b}{\a}{black!55}}
\end{tikzpicture}}
\definecolor{plusone}{HTML}{337586}
\definecolor{plustwo}{HTML}{0F2D46}
\definecolor{minusone}{HTML}{E7A32D}
\definecolor{minustwo}{HTML}{A33721}
\newcommand{\swatch}[1]{\textcolor{#1}{\rule{.92em}{.92em}}}
\begin{document}
\begin{center}
{\LARGE\bfseries Minimum Areas of Polyominoes with\\[.18em]
Prescribed Tiling Multiplicities\par}
\vspace{1.1em}
\begin{minipage}[t]{.55\linewidth}\centering
{\large Chao Yang}\\[.4em]
School of Mathematics and Statistics\\
Guangdong University of Foreign Studies\\
Guangzhou, 510006, China
\end{minipage}%
\begin{minipage}[t]{.43\linewidth}\centering
{\large Jian Shen}\\[.4em]
Department of Mathematics\\
Texas State University\\
San Marcos, TX 78666
\end{minipage}
\end{center}
\begin{abstract}
Let $s(k)$ be the minimum number of cells in a polyomino whose least positive tiling multiplicity is $k$. We allow holes, rotations, reflections and repeated copies. Yang and Zhang proved that $s(k)=O(k^7)$ and conjectured that $s(k)=O(k)$. We prove that $s(k)=k$ for every $k\ge136$. For all $k\ge2$ we have $k\le s(k)\le4k$, and $2k$ cells suffice for $k\ge12$ with the possible exception of $15$. We also answer a question of Chida et al.\ by constructing, for each $k\ge2$, a polyomino whose tiling multiplicities are exactly the positive multiples of $k$. We obtain the linear order of growth and the prescribed set of multiplicities by a divisibility argument for bounded integer solutions of convolution equations. The quantitative refinements use finite computer-assisted verifications.
\end{abstract}

\section{Introduction}\label{intro}
A \emph{polyomino} is a finite union of closed unit squares of the square grid, connected by shared edges. We allow holes. For a positive integer $m$, an \emph{$m$-fold tiling} of the plane by a polyomino $P$ is a countable family of congruent copies of $P$ such that every point off the boundaries of all the copies belongs to exactly $m$ copies. Translations, rotations and reflections are allowed. Repeated copies are counted with their multiplicities.

Let $\ZZp$ denote the set of positive integers. Following Chida et al.~\cite[Definitions 2.1--2.3]{Chida}, write
\[
 \tf(P)=\{m\in\ZZp:P\text{ admits an }m\text{-fold tiling}\},
 \qquad \ta(P)=\min\tf(P).
\]
We call $m$ a \emph{level} of $P$ if $m\in\tf(P)$, and call $\ta(P)$ its \emph{minimum tile-fold number}. Write $|P|$ for the number of cells of $P$. Chida et al.~\cite[Lemma 2.8]{Chida} observed that $|P|\in\tf(P)$. Indeed, under all integer translations each cell covers each point off the grid lines once. The count extends by local constancy to all points off the copy boundaries.

Chida et al.~\cite[Theorem 3.1]{Chida} proved that every integer $k\ge2$ occurs as a minimum tile-fold number. Thus we may define
\[
 s(k)=\min\{|P|:P\text{ is a polyomino with }\ta(P)=k\}.
\]
Since $\ta(P)\le |P|$, we have $s(k)\ge k$. Requiring level $k$ alone would give a different problem. For example, three heptominoes given by Chida et al.~\cite[Theorem 3.9]{Chida} admit every level $m\ge2$, and their minimum is 2.

The construction of Chida et al.~\cite[Section 3.1 and Open Problem 5.1]{Chida} has exponential size. They asked for a polynomial upper bound on $s(k)$. Yang and Zhang~\cite[Theorem 1]{YZ} used a Sidon set to obtain $s(k)=O(k^7)$. Yang and Zhang~\cite[Conjecture 1]{YZ} conjectured that $s(k)=O(k)$. Our first result attains the lower bound for every sufficiently large $k$.

\begin{theorem}\label{eventual}
For each integer $k\ge136$, some $k$-cell polyomino $P$ satisfies $\tf(P)=k\ZZp$. In particular,
\[
                              s(k)=k\qquad(k\ge136).
\]
\end{theorem}

Chida et al.~\cite[Open Problem 5.2]{Chida} asked whether, for each $k\ge2$, some polygon has exactly the positive multiples of $k$ as its levels. They suggested a polyomino with a hole. We answer their question for all $k$ with holes allowed.

\begin{theorem}\label{main}
For every integer $k\ge2$ there is a polyomino $P_k$ with
\[
 \tf(P_k)=k\ZZp,\qquad
 |P_k|=\begin{cases}
 20k &\text{if }k\in\{2,3,4,6,8\},\\
 4k  &\text{otherwise}.
 \end{cases}
\]
\end{theorem}

Theorem~\ref{main} alone proves the conjecture of Yang and Zhang~\cite{YZ}. For the minimum area we can use different tiles at the small levels.

\begin{theorem}\label{bounds}
For every integer $k\ge2$,
\[
                        k\le s(k)\le4k .
\]
If $k\ge12$ and $k\ne15$, then $s(k)\le2k$. Also $s(k)=k$ for $100\le k<136$ except possibly for $k=115,123,135$.
\end{theorem}

For an integer $h\ge1$ let $C_h$ be the cross consisting of a central cell and four arms of length $h$, each one cell wide. Szab\'o~\cite{Szabo} studied rational translational tilings by crosses. We determine when $C_h$ attains the area bound.

\begin{theorem}\label{sharp}
Let $h\ge1$ and $k=4h+1$. If $5\nmid k$, then $\tf(C_h)=k\ZZp$ and $s(k)=k$. If $5\mid k$, then $C_h$ admits a $(k/5)$-fold tiling.
\end{theorem}

Steinberger~\cite[Theorem 7 and Corollary 8, corrected printing]{Stein} constructed one-dimensional prototiles whose levels, including zero, form the additive semigroup generated by two prescribed positive integers. Steinberger~\cite[pp.~328--329]{Stein} also showed how rotations can lower the minimum level after thickening a tile. We require an edge-connected polyomino of linear area and allow mixed orientations.

Counting cells in lattice classes gives a tiling at the desired level. To exclude smaller levels we must allow arbitrary tilings, even those with no period. We use a common Laurent polynomial factor of all orientations. Its coefficients may be negative. This is useful since a cell set with all eight square symmetries about a cell center has area 0 or 1 modulo 4.

Theorems~\ref{main} and~\ref{sharp} have hand proofs. Theorems~\ref{eventual} and~\ref{bounds} use computer checks of explicit cell sets and polynomial identities, and a finite obstruction to a double tiling by a ten-cell polyomino. Section~\ref{sec:verify} gives the details.

Section~\ref{reduction} separates the edge directions and samples each class on a grid. Section~\ref{algebra} uses dilation and a prime ideal to reduce divisibility to a question about roots of unity. In Section~\ref{construction} we modify crosses of width two to prescribe all the levels. In Section~\ref{sec:large} we impose symmetry on the common factor to attain every sufficiently large area. Section~\ref{sec:small} treats smaller levels by residue counts and a local covering argument. Section~\ref{ordinary} uses the two intersecting bars of a cross to analyze its cell polynomial. Section~\ref{sec:end} records 52 intervals, identifies the lower bounds obtained by enumeration and poses three questions.

\section{Reduction to the Integer Grid}\label{reduction}
Index the cells of $P$ by their lower left corners, and let $D\subset\ZZ^2$ be the resulting set. Denote the eight signed coordinate permutations by $\mathcal D$. Up to translation, the cell sets of the grid orientations of $P$ are $D_\sigma=\sigma D$, $\sigma\in\mathcal D$. In fact a reflection of a unit cell changes the chosen corner by the same integer vector for all cells.

\begin{lemma}\label{geometry}
A positive integer $b$ belongs to $\tf(P)$ if and only if there are functions $f_\sigma:\ZZ^2\to\{0,1,\ldots,b\}$, $\sigma\in\mathcal D$, such that
\begin{equation}\label{sample}
        \sum_{\sigma\in\mathcal D}\ \sum_{v\in D_\sigma} f_\sigma(n-v)=b
                          \qquad(n\in\ZZ^2).
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that we have a $b$-fold tiling of the plane. Only finitely many copies meet a fixed disk. Indeed, they lie in the disk enlarged by the diameter of $P$. The sum of the areas of any finite selection of them is at most $b$ times the area of the enlarged disk, since the countable union of the boundaries has measure zero.

Put two copies in the same class if their unordered pairs of unoriented edge directions coincide. We show that each nonempty class has constant multiplicity. Join two points off all the boundaries by a polygonal path which crosses edges transversely and avoids all vertices and intersections of nonparallel edges. To obtain such a path take a disk containing the two points in its interior. There are only finitely many boundary segments in the disk, so one can choose an intermediate point off finitely many lines and join it to both points.

At each crossing all edges present are parallel. Their common direction determines the perpendicular direction, so the count of only one class can change. The total count on the two sides is the same. Thus the count of this class also stays the same. By local finiteness, the count extends to every point off the boundaries of the class itself. Each nonempty class has positive multiplicity since a copy contains an open disk. There are at most $b$ classes, and their multiplicities sum to $b$.

Rotate one class of multiplicity $b'$ to make its edges horizontal and vertical. Each copy is now a translate by $t\in\mathbb R^2$ of the union of the unit cells indexed by some $D_\sigma$. Choose $u\in[0,1)^2$ so that $u_i\not\equiv t_i\pmod1$ for every such $t$ and $i=1,2$. This excludes only countably many values of each coordinate. Put
\[
 a(t)=(\lceil t_1-u_1\rceil,\lceil t_2-u_2\rceil).
\]
Then $u+a(t)$ is the unique point of $u+\ZZ^2$ in $t+(0,1)^2$. Consequently the sampled indices of the copy are precisely $a(t)+D_\sigma$.

Counting at $u+n$ gives \eqref{sample} with right side $b'$ for this class, where the functions count the copies of each orientation at each offset. Add the functions over all classes. Their entries are nonnegative integers bounded by $b$, as any one entry contributes to the count at a cell of its copy.

Conversely, place $f_\sigma(a)$ copies of $D_\sigma$ at offset $a$ for each $\sigma$ and $a$. Equation~\eqref{sample} gives the required count off the grid lines, and local constancy gives it off all copy boundaries.
\end{proof}

We shall often specify a tiling by a surjective homomorphism $\ell:\ZZ^2\to G$ onto a finite abelian group. To place an oriented cell set $E$ at a residue $t\in G$ means to take its translates by all vectors $a$ with $\ell(a)=t$. At a site of residue $r$ these copies contribute
\begin{equation}\label{rescount}
                 |\{v\in E:\ell(v)+t=r\}|.
\end{equation}
Indeed, each such cell gives exactly one translation covering the site.

\section{Divisibility of the Tiling Multiplicity}\label{algebra}
For $v=(v_1,v_2)\in\ZZ^2$, write $Z^v=X^{v_1}Y^{v_2}$. A Laurent polynomial $Q=\sum_v c_v Z^v$ acts on functions on $\ZZ^2$ by convolution,
\[
                 (Qg)(n)=\sum_v c_v g(n-v).
\]
Multiplication of polynomials corresponds to composition of these operators. We write $Qg=b$ when $Qg$ is the constant function with value $b$. For a finite set $E\subset\ZZ^2$ write $M_E=\sum_{v\in E} Z^v$. We also write $M_P=M_D$. Equation~\eqref{sample} becomes
\begin{equation}\label{mixed}
                         \sum_{\sigma\in\mathcal D} M_{D_\sigma}f_\sigma=b .
\end{equation}

\subsection{A divisibility lemma}
Horak and Kim~\cite[Theorem 14]{HK} gave a necessary common-zero condition for translational tilings of $\ZZ^d$ at level one. We need a condition which detects the full power of a prime dividing a level. Factoring the polynomials in \eqref{mixed} leads to a single equation in which both the coefficients and the unknown function may take negative values.

For a prime $p$, let $\mup$ be the group of complex roots of unity of $p$-power order, including 1. Let $v_p(N)$ denote the exponent of $p$ in a positive integer $N$. If $U=Z^v$ with $v\ne(0,0)$ and $m\ge2$, put $G_m(U)=1+U+\cdots+U^{m-1}$.

\begin{lemma}\label{div}
Fix a prime $p$. Let $Q\in\ZZ[X^{\pm1},Y^{\pm1}]$ with $N=Q(1,1)>0$. Suppose that $Qg=b$ for a bounded integer-valued function $g$ on $\ZZ^2$ and a positive integer $b$. Suppose $Q$ has only finitely many zeros in $\mup^2$ and that a product $A$ of polynomials $G_m(U)$ vanishes at all these zeros. Then
\[
                              p^{v_p(N)}\mid A(1,1)b.
\]
In particular, if there are no such zeros, we may take the empty product $A=1$.
\end{lemma}

We use the dilation and grouping arguments of Kari and Szabados~\cite[Lemmas 7 and 8 of the preprint]{KS}. See also the dilation lemma of Greenfeld and Tao~\cite[Lemma 3.1]{GT}. The choice of a prime ideal below restricts the orders of all the torsion elements to powers of the single prime $p$.

\begin{proof}
We first record a consequence of boundedness. If $G_m(U)^j f=0$ for a bounded function $f$ and $j\ge1$, multiplication by $(1-U)^j$ gives
\[
                        (1-U^m)^j f=0.
\]
On each orbit of translation by $mv$ the $j$th differences vanish. A bounded sequence with this property is constant, since it is a polynomial sequence of degree at most $j-1$. Thus $U^mf=f$. Now $U G_m(U)f=G_m(U)f$, so $G_m(U)^jf=m^{j-1}G_m(U)f$. Hence $G_m(U)f=0$. Applying this argument to one factor at a time, and absorbing the other factors into the bounded function, shows that $A^jf=0$ implies $Af=0$. This holds for the empty product as well.

Suppose the conclusion fails. Put $h=Ng-b$, so that $Qh=0$. Let $I$ be the ideal of all Laurent polynomials annihilating $h$ in $R=\CC[X^{\pm1},Y^{\pm1}]$. Consider the multiplicatively closed set
\[
 \mathcal S=\{A^jL:j\ge0,\ L\in\ZZ[X^{\pm1},Y^{\pm1}],\ p\nmid L(1,1)\}.
\]
If $A^jL\in I$, the preceding argument applied to $Lh$ gives $ALh=0$. This also holds if $j=0$. Therefore
\[
                    N(ALg)(n)=b A(1,1)L(1,1)\qquad(n\in\ZZ^2).
\]
The left side is a multiple of $N$ and $p\nmid L(1,1)$, contrary to $p^{v_p(N)}\nmid b A(1,1)$. We have proved $I\cap\mathcal S=\varnothing$.

Choose an ideal $J$ maximal among the ideals containing $I$ and disjoint from $\mathcal S$. This is possible since $R$ is Noetherian, being a localization of $\CC[X,Y]$. The ideal $J$ is prime. In fact, if $U,V\notin J$ and $UV\in J$, then $J+(U)$ and $J+(V)$ both meet $\mathcal S$. Multiplying one such element from each ideal gives an element of $J\cap\mathcal S$, since $\mathcal S$ is closed under multiplication.

Let $x,y$ be the images of $X,Y$ in the fraction field of $R/J$. They are nonzero. This field contains $\CC$, so each root of unity in it is a complex constant. We claim that every root of unity of the form $w=x^i y^j$, $i,j\in\ZZ$, belongs to $\mup$. Otherwise, $w$ has order $p^a d$, where $d>1$ and $p\nmid d$. Since $w^{p^a}$ has order $d$,
\[
                       \sum_{s=0}^{d-1}(X^iY^j)^{p^a s}\in J.
\]
Its value at $(1,1)$ is $d$, contrary to $J\cap\mathcal S=\varnothing$.

Write $Q=\sum_{v\in E}c_v Z^v$, where $E$ is its finite support. Let $B_*=\|h\|_\infty\sum_{v\in E}|c_v|$ and let $M$ be the product of the primes at most $B_*$, with empty product 1. Suppose that $Q(X^a,Y^a)h=0$ for a positive integer $a$. If $\ell>B_*$ is prime, then
\[
            Q(X^{a\ell},Y^{a\ell})h
              \equiv Q(X^a,Y^a)^\ell h=0\pmod\ell.
\]
The congruence follows by raising the polynomial to the $\ell$th power in characteristic $\ell$. Every entry on the left has absolute value at most $B_*$, so each is zero. Since every prime factor of $1+sM$ exceeds $B_*$, induction starting with $a=1$ gives
\begin{equation}\label{dilation}
              Q(X^{1+sM},Y^{1+sM})\in I\qquad(s=0,1,\ldots).
\end{equation}

For $v\in E$, put $w_v=x^{v_1}y^{v_2}$. Group the terms according to the distinct values $\lambda$ of $w_v^M$. Evaluating \eqref{dilation} in the field gives
\[
            0=\sum_{v\in E}c_v w_v^{1+sM}
              =\sum_\lambda\lambda^s\sum_{w_v^M=\lambda}c_v w_v .
\]
If there are $d$ groups, the first $d$ equations form a Vandermonde system with nonzero determinant. Thus
\begin{equation}\label{group}
                       \sum_{w_v^M=\lambda}c_v w_v=0
                           \qquad\text{for every }\lambda .
\end{equation}

By the structure theorem for finitely generated abelian groups, the multiplicative group $G=\langle x,y\rangle$ is the direct product of its torsion subgroup and a free abelian group. The torsion subgroup is contained in $\mup$. Let $\pi:G\to\mup$ be any homomorphism fixing this subgroup pointwise.

Choose a representative $w_0$ in one group of \eqref{group}. For each $w_v$ in the same group, $(w_v/w_0)^M=1$. Thus $\pi$ fixes all these ratios, and
\[
 \sum_{w_v^M=\lambda}c_v\pi(w_v)
 =\pi(w_0)\sum_{w_v^M=\lambda}c_v\pi(w_v/w_0)
 =\frac{\pi(w_0)}{w_0}\sum_{w_v^M=\lambda}c_v w_v=0.
\]
Summing over the groups gives $Q(\pi(x),\pi(y))=0$. If the free part of $G$ had positive rank, the image of one of its basis elements could take infinitely many values in $\mup$. These choices give distinct pairs $(\pi(x),\pi(y))$, since $x,y$ generate $G$. This contradicts the finiteness of the zero set.

It follows that $x,y\in\mup$. Since $Q\in I\subseteq J$, we have $Q(x,y)=0$, so $A(x,y)=0$. This puts $A$ in $J\cap\mathcal S$, a contradiction.
\end{proof}

\subsection{A common factor for all orientations}
To apply Lemma~\ref{div} to a mixture of orientations, we use a common factor of their cell polynomials. We need no sign condition on the factor or on any of the quotients.

\begin{prop}\label{common}
Suppose that $Q$ and $R_\sigma$ are integer Laurent polynomials such that
\[
                 M_{D_\sigma}=Q R_\sigma\qquad(\sigma\in\mathcal D),
                 \qquad N=Q(1,1)>0 .
\]
Let $k\ge2$ be an integer. Suppose that for every prime $p\mid k$ the zero set of $Q$ in $\mup^2$ is finite and there is a product $A_p$ as in Lemma~\ref{div} vanishing on this set, with
\begin{equation}\label{val}
                  v_p(N)\ge v_p(k)+v_p(A_p(1,1)).
\end{equation}
Then every level of $P$ is divisible by $k$. If $P$ admits a $k$-fold tiling, then $\tf(P)=k\ZZp$.
\end{prop}
\begin{proof}
For a level $b$, take the functions in \eqref{mixed}. Since $R_\sigma$ has finitely many integer coefficients, $g=\sum_\sigma R_\sigma f_\sigma$ is bounded and integer-valued. We have $Qg=b$. Lemma~\ref{div} gives $v_p(b)\ge v_p(N)-v_p(A_p(1,1))\ge v_p(k)$ for each $p\mid k$. Hence $k\mid b$. Superposing copies of a $k$-fold tiling realizes every positive multiple of $k$.
\end{proof}

In particular, we can take $A_p=1$ if $Q$ has no zero in $\mup^2$. We will often have $N=k$ and use this case for every $p\mid k$.

\begin{table}[htbp]
\centering\small
\caption{Notation used in the constructions.}\label{notation}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
$|P|,\ \tf(P),\ \ta(P)$ & Area, set of positive levels, and least level of $P$\\
$s(k)$ & Least area of a polyomino with minimum tile-fold number $k$\\
$D_\sigma,\ M_{D_\sigma}$ & Oriented cell set and its Laurent polynomial\\
$Z^v$ & $X^{v_1}Y^{v_2}$ for $v=(v_1,v_2)$\\
$Q,\ N$ & Common factor and its value at $(1,1)$\\
$\mup$ & Roots of unity whose orders are powers of $p$, including $1$\\
$A_p$ & Product of geometric sums vanishing on the indicated zeros of $Q$\\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Polyominoes with Prescribed Tiling Multiplicities}\label{construction}
We first prove Theorem~\ref{main}. The main difficulty is to find one construction that works for all prime divisors of $k$. We arrange the cells in quartets. The four parity classes then give the desired tiling, and the two factors coming from parity can be removed before we test the remaining polynomial for zeros.

\subsection{Two families of modified crosses}
Let $S$ be a nonempty finite set of pairs of nonnegative integers, closed under interchange of coordinates. Reflect the cells indexed by $S$ in both coordinate axes and include the original cells. Each $(i,j)\in S$ gives four indices
\[
                         \{i,-i-1\}\times\{j,-j-1\}.
\]
Let $P(S)$ be the union of the resulting cells. It has all eight symmetries of the square. The quartets are disjoint, and each represents the four parity classes exactly once. Thus $|P(S)|=4|S|$ and translations by $2\ZZ^2$ give a tiling of multiplicity $|S|$. Indeed the number of copies covering the interior of a grid cell is the number of tile cells in its parity class. Local constancy extends this count to points off all tile boundaries.

For an integer $i\ge0$ put
\[
        F_i(z)=\sum_{a=-i}^i(-1)^{i-a}z^a,\qquad
        (1+z^{-1})F_i(z)=z^i+z^{-i-1}.
\]
Summing the four monomials for each $(i,j)$ gives
\begin{equation}\label{mask}
\begin{aligned}
 Q_S(X,Y)&=\sum_{(i,j)\in S}F_i(X)F_j(Y),\\
 M_{P(S)}(X,Y)&=(1+X^{-1})(1+Y^{-1})Q_S(X,Y).
\end{aligned}
\end{equation}
Since $F_i(1)=1$, we have $Q_S(1,1)=|S|$.

\begin{prop}\label{criterion}
Suppose that $P(S)$ is edge-connected and admits a $k$-fold tiling, where $k\mid |S|$. If for each prime $p\mid k$ the polynomial $Q_S$ has no zero in $\mup^2$, then $\tf(P(S))=k\ZZp$.
\end{prop}
\begin{proof}
All grid orientations of $P(S)$ are translates of $P(S)$. By \eqref{mask}, $Q_S$ divides each oriented cell polynomial, since translation multiplies the polynomial by a monomial. Apply Proposition~\ref{common} with $N=|S|$ and $A_p=1$ for every prime divisor of $k$.
\end{proof}

For an integer $r\ge0$ and a set $H$ of pairs of nonnegative integers, put
\[
 A_r=\{(i,0),(0,i):0\le i<r\},\qquad
 H^*=H\cup\{(j,i):(i,j)\in H\},\qquad S=A_r\cup H^*.
\]
Each diagonal pair is counted once in $H^*$. In all our constructions $H^*$ is disjoint from $A_r$. When $r=0$ we have $A_0=\varnothing$. When $r>0$ the cells from $A_r$ and their reflections form a cross with arms two cells wide.

We use the following two families, denoted by $\OO$ and $\EE$ according to the parity of $k$.
\begin{equation}\label{families}
\begin{array}{c|lcl}
 &\text{Range}&r&H\\ \hline
 \OO& k\text{ odd},\ k\ge17 &(k-3)/2&\{(1,3),(1,6)\}\\
 \EE& k\text{ even},\ k\ge26,\ k\notin\{36,62\}
 &(k-6)/2&\{(1,1),(1,5),(1,6),(1,9)\}.
\end{array}
\end{equation}
Here $|A_r|=2r-1$. In one quadrant we add 4 cells in $\OO$ and 7 in $\EE$. Thus $|S|=k$. Since $r\ge7$ in $\OO$ and $r\ge10$ in $\EE$, each extra cell shares an edge with the cross. Figure~\ref{bigfig} illustrates the construction.

\begin{figure}[htbp]
\centering
\begin{minipage}[b]{.465\linewidth}\centering
\crossfig{.235cm}{10}{1/3,1/6}\\[2pt]
$\OO,\quad k=23$
\end{minipage}
\begin{minipage}[b]{.465\linewidth}\centering
\crossfig{.196cm}{12}{1/1,1/5,1/6,1/9}\\[2pt]
$\EE,\quad k=30$
\end{minipage}
\caption{The light cells form the cross. The dark cells are obtained from $H^*$ by reflection. The two polyominoes have 92 and 120 cells, respectively.}\label{bigfig}
\end{figure}

\subsection{A test for a prime power}
Fix a prime $p\mid k$ and put $Q=Q_S$. Since $Q(1,1)=|S|>0$, at a zero in $\mup^2$ the larger of the two orders is $q=p^a$ for some $a\ge1$. Interchange the coordinates if necessary. The second coordinate is a power of the first, since the latter generates the $q$th roots of unity. By Galois conjugation and $F_i(z^{-1})=F_i(z)$, a zero would give
\begin{equation}\label{slope}
 Q(\zeta,\zeta^j)=0,\qquad \zeta=e^{2\pi\mathrm i/q},\qquad
 0\le j\le\lfloor q/2\rfloor .
\end{equation}
Here $\mathrm i$ is the imaginary unit. In particular $j=0$ allows the second coordinate to be 1.

Put $s=q/p$. The cyclotomic polynomial $\Phi_q(z)=1+z^s+\cdots+z^{(p-1)s}$ reduces modulo $p$ to $(z-1)^{q-s}$, since $z^q-1=(z-1)^q$ and $z^s-1=(z-1)^s$ in $\FF_p[z]$, where $\FF_p$ denotes the field of $p$ elements. Its degree is $\varphi(q)=q-s$. It is irreducible over $\QQ$ by Eisenstein's criterion applied to $\Phi_q(1+z)$, whose constant term is $p$.

Thus \eqref{slope} implies that $\Phi_q$ divides $Q(z,z^j)$ after negative powers are cleared. Since $\Phi_q$ is monic, the quotient has integer coefficients. Reduction modulo $p$ gives the necessary condition
\begin{equation}\label{power}
              (z-1)^{\varphi(q)}\mid Q(z,z^j)
                  \quad\text{in }\FF_p[z,z^{-1}].
\end{equation}
The monomial used to clear negative powers is a unit at 1.

To test \eqref{power}, put
\[
           u=z+z^{-1}-2=\frac{(z-1)^2}{z},\qquad v_j=z^j+z^{-j}-2 .
\]
The recurrence
\begin{equation}\label{vrec}
      v_0=0,\quad v_1=u,\quad v_{j+1}=(2+u)v_j-v_{j-1}+2u\quad(j\ge1)
\end{equation}
shows that $v_j$ is an integral polynomial in $u$ with zero constant term. If the first nonzero term of $Q(z,z^j)$ modulo $p$ has degree $d$ in $u$, its order at $z=1$ is exactly $2d$. Hence \eqref{slope} is impossible whenever $2d<\varphi(q)$.

\subsection{Calculating the coefficients}
For $r\ge0$ let $B_r(z)=\sum_{i=0}^{r-1}F_i(z)$, with $B_0(z)=0$. Summing alternating coefficients gives
\[
                    B_r(z)=\sum_{a=0}^{r-1}z^{1-r+2a}.
\]
Let $\delta_r$ be 1 for $r>0$ and 0 for $r=0$. The origin is counted twice in the two arms when $r>0$. We therefore have
\begin{equation}\label{crossformula}
       Q(X,Y)=B_r(X)+B_r(Y)-\delta_r+
                 \sum_{(i,l)\in H^*}F_i(X)F_l(Y).
\end{equation}

Since $F_0=1$, $F_1=1+u$ and $F_{i+1}=(2+u)F_i-F_{i-1}$ for $i\ge1$, Pascal's identity gives
\begin{equation}\label{expansion}
 F_i(z)=\sum_{d=0}^i\binom{i+d}{2d}u^d,\qquad
 B_r(z)=\sum_{d=0}^{r-1}\binom{r+d}{2d+1}u^d .
\end{equation}
Indeed the centered second difference in $i$ of $\binom{i+d}{2d}$ is $\binom{i+d-1}{2d-2}$ for $d\ge1$. Summing the first formula over $i$ gives the second.

For integers $d\ge1$ define $a_d=\sum_{(i,l)\in H^*}\binom{i+d}{2d}$. Throughout we use $\binom{n}{t}=0$ when $0\le n<t$. For $v=v_j$ write
\begin{equation}\label{quadratic}
 Q(z,z^j)=|S|+A(u+v)+C(u^2+v^2)+Duv+
                       \text{terms of total degree at least 3}.
\end{equation}
By \eqref{crossformula} and \eqref{expansion},
\begin{equation}\label{ACD}
  A=\binom{r+1}{3}+a_1,\qquad C=\binom{r+2}{5}+a_2,\qquad
  D=\sum_{(i,l)\in H^*}\binom{i+1}{2}\binom{l+1}{2}.
\end{equation}
For convenience we summarize the notation used in the case analysis.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}\toprule
Symbol & Meaning\\\midrule
$k,\ |S|$ & prescribed minimum and number of cells in one quadrant\\
$r,\ H^*$ & arm parameter and added indices in the quadrant\\
$Q,\ F_i,\ B_r$ & polynomial in \eqref{mask}, reflected cell factor and sum of arm factors\\
$p,\ q,\ j$ & prime divisor of $k$, maximum root order and exponent in \eqref{slope}\\
$u,\ v$ & $z+z^{-1}-2$ and $z^j+z^{-j}-2$\\
$A,\ C,\ D$ & linear, pure quadratic and mixed coefficients in \eqref{quadratic}\\\bottomrule
\end{tabular}
\end{center}

We collect the tests that will be used both for \eqref{families} and for the exceptional values of $k$. For $p\ge5$ put $L=2C-D+A/6$ in $\FF_p$.

\begin{lemma}\label{tests}
Suppose $p\mid |S|$ and \eqref{slope} holds. The following assertions are in $\FF_p$.
\begin{enumerate}
\setlength\itemsep{1pt}
\item[(i)] If $p\ge5$ and $A\ne0$, then $j^2=-1$. If also $\varphi(q)>4$, then $L=0$.
\item[(ii)] If $p=3$ and $q\ge9$, then $A=0$ and either $C=0$ or $2C+D=0$.
\item[(iii)] If $p=2$ and $q\ge16$, then $D=0$ for odd $j$, and $A=C=0$ for even $j$.
\end{enumerate}
\end{lemma}
\begin{proof}
Comparing terms of degrees one and two in \eqref{vrec} gives
\[
                 v_j=j^2u+\frac{j^2(j^2-1)}{12}u^2+O(u^3).
\]
Here and below $O(u^d)$ denotes a multiple of $u^d$. Indeed, the second differences of the two coefficients as functions of $j$ are $2$ and $j^2$, respectively, and the initial values follow from $v_0$ and $v_1$.

For $p\ge5$ we have $\varphi(q)\ge4$. By \eqref{power}, the linear coefficient $A(1+j^2)$ vanishes. If $\varphi(q)>4$, the quadratic coefficient must vanish as well, giving
\begin{equation}\label{second}
             C(1+j^4)+Dj^2+\frac A{12}j^2(j^2-1)=0 .
\end{equation}
If $A\ne0$, then $j^2=-1$, and \eqref{second} reduces to $L=0$.

For $p=3$, $q\ge9$, we have $\varphi(q)\ge6$. Since $j^2=0$ or 1, the linear coefficient forces $A=0$. Thus the entire term $A(u+v)$ vanishes. The quadratic coefficient is now $C$ or $2C+D$.

For $p=2$, $q\ge16$, we have $\varphi(q)\ge8$. If $j$ is even, then $v_j=O(u^2)$ modulo 2. Vanishing of the linear term forces $A=0$, and then the quadratic term gives $C=0$. If $j$ is odd, then $8\mid j^2-1$, so the integer $j^2(j^2-1)/12$ is even. Thus $v_j=u+O(u^3)$ modulo 2 and the quadratic coefficient is $D$.
\end{proof}

\subsection{Excluding zeros for the two families}\label{general}
By Proposition~\ref{criterion}, it suffices to exclude \eqref{slope} for every prime $p\mid k$ in \eqref{families}. The added cells are chosen so that the first two coefficients usually suffice. The following table gives the contributions of the added cells, obtained from \eqref{expansion} and \eqref{ACD}.
\begin{equation}\label{extras}
\begin{array}{c|rrrrr}
      &a_1&a_2&a_3&a_4&D\\\hline
 \OO  &29&75&85&45&54\\
 \EE  &85&435&1036&1341&163
\end{array}
\end{equation}
For example, in $\OO$ we have $a_1=1+6+1+21=29$ and $D=2(6+21)=54$.

\subsubsection{Primes at least seven}
Suppose that $p\ge7$. Since $k=2r+3$ in $\OO$ and $k=2r+6$ in $\EE$, we may substitute $r=-3/2$ and $r=-3$, respectively, in the field $\FF_p$. The denominators in $\binom{r+1}3=r(r^2-1)/6$ and $\binom{r+2}5=r(r^2-1)(r^2-4)/120$ are invertible. Thus
\[
\begin{array}{c|cccc}
     & r & A & C & L\\ \hline
 \OO &-3/2&459/16&75+7/256&12907/128\\
 \EE &-3&81&434&1437/2
\end{array}
\]
If $A\ne0$, Lemma~\ref{tests}(i) implies $j^2=-1$ and $L=0$, since $\varphi(q)\ge6$. In particular $p\equiv1\pmod4$. But $1437=3\cdot479$, and $12907$ and $479$ are primes congruent to 3 modulo 4. Their primality follows by trial division by primes at most 113 and 21, respectively.

If $A=0$, then $459=3^3\cdot17$ shows that we are in $\OO$ with $p=17$. In this case $C=-3$ and $D=3$ in $\FF_{17}$. Equation~\eqref{second} gives
\[
                     j^4-j^2+1=0.
\]
Multiplying by $j^2+1$ gives $j^6=-1$. Also $j^2\ne-1$ by the preceding equation. Thus $j$ has order 12 in a group of order 16, a contradiction.

\subsubsection{Higher powers of 2 and 3}
To calculate $\binom{r+d}{2d+1}$ modulo $p$, it suffices to know $r$ modulo any power $p^e>2d+1$. Indeed increasing $r$ by $p^e$ multiplies $(1+t)^{r+d}$ by $1+t^{p^e}$ modulo $p$. This leaves its coefficient of $t^{2d+1}$ unchanged.

Suppose first that $p=2$ and $q\ge16$. Only $\EE$ occurs. By \eqref{extras}, $D$ is odd. Also $A$ is even exactly when $\binom{r+1}3$ is odd, or $r\equiv2\pmod4$. In this case $r+2$ is a multiple of 4, so $\binom{r+2}5$ is even and $C$ is odd. Both parity assertions follow from $(1+t)^4\equiv1+t^4\pmod2$. This contradicts Lemma~\ref{tests}(iii).

Suppose next that $p=3$ and $q\ge9$. In both families $3\mid r$. By \eqref{ACD} and \eqref{extras} the pairs $(A,C)$ modulo 3 are
\[
\begin{array}{c|ccc}
 r\bmod 9 &0&3&6\\ \hline
 \OO &(2,0)&(0,1)&(1,2)\\
 \EE &(1,0)&(2,1)&(0,2).
\end{array}
\]
Whenever $A=0$, the pair $(C,D)$ is $(1,0)$ or $(2,1)$. In each case $C$ and $2C+D$ are nonzero, contrary to Lemma~\ref{tests}(ii).

\subsubsection{Higher powers of 5}
Work over $\FF_5$ and suppose $q\ge25$. Since $5\mid k$, we have $r\equiv1+5t$ in $\OO$ or $r\equiv2+5t$ in $\EE$ modulo 25, with $0\le t\le4$. In both cases $\binom{r+2}5\equiv t\pmod5$ by $(1+x)^5\equiv1+x^5\pmod5$. Consequently
\[
             (A,C,D)=
        \begin{cases}(4,t,4)&\text{in }\OO,\\
                      (1,t,3)&\text{in }\EE.
        \end{cases}
\]
By Lemma~\ref{tests}(i), $j\equiv\pm2\pmod5$ and $2C-D+A/6=0$. It follows that $t=0$ in $\OO$ and $t=1$ in $\EE$. Thus $r\equiv1$ or $7\pmod{25}$, respectively.

We need two more coefficients. We first show that for some $c\in\FF_5$,
\begin{equation}\label{five}
                 v_j=-u+u^2+cu^3+O(u^5).
\end{equation}
In particular the coefficient of $u^4$ is zero. To see this, replace $j$ by $-j$ if necessary and write $j=2+5b$, where $b$ is an integer. Since $v_{-j}=v_j$, this does not change $v_j$. Put $w=z^5$. In characteristic 5,
\[
           w+w^{-1}=2+u^5,\qquad w-w^{-1}=(z-z^{-1})^5.
\]
It follows that $w^b+w^{-b}=2+O(u^5)$ and
\[
           w^b-w^{-b}=(w-w^{-1})(b+O(u^5)).
\]
For $b>0$ the quotient in the latter formula is $B_b(w)$ by the geometric sum, so the assertion follows from \eqref{expansion}. The cases $b=0$ and $b<0$ follow by substitution and change of sign.

Using the sum and difference of $z^2$ and $z^{-2}$, we obtain
\[
\begin{aligned}
 v_j&=\tfrac12(z^2+z^{-2})(w^b+w^{-b})
      +\tfrac12(z^2-z^{-2})(w^b-w^{-b})-2\\
    &=v_2+\tfrac b2(2+u)u^3(4+u)^3+O(u^5).
\end{aligned}
\]
Here $(z-z^{-1})^2=u(4+u)$. Now $v_2=4u+u^2$ and the coefficient of $u$ in $(2+u)(4+u)^3$ is $160$. This proves \eqref{five} with $c=-b$ in $\FF_5$.

For $d=3,4$, the pure coefficients of $u^d$ are $\binom{r+d}{2d+1}+a_d$. At $r\equiv1,7\pmod{25}$ they give $(0,0)$ in $\OO$ and $(1,1)$ in $\EE$, respectively. Since every extra pair has an entry 1 and $F_1=1+u$, the coefficients of $u^2v,u^3v,u^2v^2$ are $a_2,a_3,0$, respectively. Thus through total degree four the two polynomials are
\[
\begin{aligned}
 \OO\qquad &4(u+v)+4uv,\\
 \EE\qquad &(u+v)+(u^2+v^2)+3uv+(u^3+v^3)\\
            &\hspace{4em}+(u^4+v^4)+(u^3v+uv^3).
\end{aligned}
\]
On substituting \eqref{five}, these expressions reduce modulo $u^5$ to
\[
 \begin{aligned}
   \OO\qquad &4(c+1)u^3+4cu^4,\\
   \EE\qquad &(c+1)u^3+(c+4)u^4 .
 \end{aligned}
\]
In neither case can both coefficients vanish. The order at $z=1$ is at most $8<20\le\varphi(q)$, contradicting \eqref{power}.

\subsubsection{The remaining orders}
We are left with $q=3,5$ in the odd family and $q=2,3,4,5,8$ in the even family. We use \eqref{crossformula} and the identities
\begin{equation}\label{Bvalues}
 B_r(1)=r,\qquad B_r(-1)=(-1)^{r-1}r,\qquad
 B_r(e^{\mathrm i\theta})=\frac{\sin(r\theta)}{\sin\theta}
       \quad(\sin\theta\ne0).
\end{equation}
They follow from the geometric sum for $B_r$. The added terms can be evaluated using $F_i=B_{i+1}-B_i$.

At order 3, $3\mid r$ in both families. At order 5, $r\equiv1,2\pmod5$ in $\OO,\EE$, respectively. For $q=5$ put $\omega=\zeta^2+\zeta^3=-(1+\sqrt5)/2$. The values of $Q(\zeta,\zeta^j)$ are
\[
\begin{array}{cc|ccc}
 q&\text{Family}&j=0&j=1&j=2\\ \hline
 3&\OO&r-3&-9&\\
 3&\EE&r-6&-9&\\
 5&\OO&r-8-4\omega&21+12\omega&5\\
 5&\EE&r-10-6\omega&4+3\omega&-5 .
\end{array}
\]
For instance, at order 5, $F_i(\zeta)$ repeats with period 5 and begins with
$1,-2-\omega,2+2\omega,-2-\omega,1$. In passing to $\zeta^2$ we replace $\omega$ by $-1-\omega$. In $\OO$, $B_r(\zeta)=B_r(\zeta^2)=1$, so the last entry is
\[
          1+4(-2-\omega)(\omega-1)=5
\]
by $\omega^2+\omega=1$. None of the entries is zero, since $\omega$ is irrational and $r\ge7$ in $\OO$, $r\ge10$ in $\EE$.

For the even family put $b_r=(-1)^{r-1}r$ and $s_r=\sin(\pi r/2)$. At orders 2 and 4 the corresponding table is
\[
\begin{array}{c|ccc}
 q & j=0 & j=1 & j=2\\ \hline
 2 & r+b_r-30 & 2b_r+110 &\\
 4 & r+s_r-8 & 2s_r+6 & b_r+s_r+28 .
\end{array}
\]
Here $F_i(-1)=(-1)^i(2i+1)$, and $F_i(\mathrm i)$ repeats as $1,-1,-1,1$.
In the first row, the first entry vanishes only for $r=15$. The second would require $r$ to be even and equal to 55. In the second row, the first two entries are positive since $r\ge10$. The last can vanish only for even $r$, in which case $s_r=0$ and $r=28$. This explains the two exclusions $k=36,62$ in \eqref{families}.

For $q=8$ put $\alpha=\sqrt2$. The values of $F_i(\zeta)$ begin with
\[
           1,\ \alpha-1,\ 1-\alpha,\ -1,\ -1,\ 1-\alpha,\ \alpha-1,\ 1
\]
and repeat with period 8. For $\zeta^3$ replace $\alpha$ by $-\alpha$. Subtracting $B_r(\zeta)+B_r(\zeta^j)$ from $Q(\zeta,\zeta^j)$ gives, for $j=0,1,2,3,4$ in order,
\[
                  -6+5\alpha,\quad 8-6\alpha,\quad
                  4-5\alpha,\quad -4,\quad 22-23\alpha .
\]
By \eqref{Bvalues} each of the two subtracted terms is an integer or $\pm\alpha$. Their sum cannot cancel a coefficient of $\alpha$ of absolute value at least 5. For $j=3$ their sum has absolute value at most $2\sqrt2<4$.

This excludes \eqref{slope} for every prime power required by Proposition~\ref{criterion}. Thus both families in \eqref{families} satisfy Theorem~\ref{main}. In particular we have $s(k)\le4k$ for all $k\ge63$. Together with the existence theorem of Chida et al.~\cite[Theorem 3.1]{Chida}, this already proves the conjecture of Yang and Zhang~\cite[Conjecture 1]{YZ}. We next give the exact constructions needed to complete Theorem~\ref{main}.

\subsection{The remaining values of \texorpdfstring{$k$}{k}}\label{finite}
The values omitted from \eqref{families} are the odd integers from 3 to 15, the even integers from 2 to 24, and 36 and 62. Table~\ref{smalltab} specifies $S=A_r\cup H^*$ for these values. We abbreviate $(i,j)$ by the two digits $ij$. As before, $H^*$ includes the transposes. The last three columns, computed by \eqref{ACD}, will be used to exclude prime-power zeros.

\begin{table}[htbp]
\centering
\caption{The remaining constructions and their coefficients in \eqref{quadratic}.}\label{smalltab}
\small
\begin{tabular}{@{}rrrlrrr@{}}
\toprule
$k$ & $|S|$ & $r$ & $H$ & $A$ & $C$ & $D$\\
\midrule
2 & 10 & 0 & $03,04,13,22,23,33$ & 41 &37&93\\
3 & 15 & 6 & $13,15$ &58&96&42\\
4 & 20 & 7 & $11,14,16,24$ &103&227&123\\
5 & 5 & 0 & $02,11,12$ &8&2&7\\
6 & 30 & 13 & $11,16,19$ &433&3403&133\\
7 & 7 & 4 & $\varnothing$ &10&6&0\\
8 & 40 & 16 & $11,13,14,15,17$ &744&8749&119\\
9 & 9 & 5 & $\varnothing$ &20&21&0\\
10 & 10 & 0 & $02,11,12,22,23,24$ &33&25&112\\
11 & 11 & 6 & $\varnothing$ &35&56&0\\
12 & 12 & 5 & $12,22$ &27&23&15\\
13 & 13 & 7 & $\varnothing$ &56&126&0\\
14 & 14 & 7 & $11$ &57&126&1\\
15 & 15 & 7 & $14$ &67&141&20\\
16 & 16 & 7 & $11,14$ &68&141&21\\
18 & 18 & 8 & $11,16$ &107&322&43\\
20 & 20 & 8 & $11,12,16$ &111&323&49\\
22 & 22 & 10 & $11,17$ &195&918&57\\
24 & 24 & 10 & $11,12,16$ &192&863&49\\
36 & 36 & 17 & $11,12$ &821&11629&7\\
62 & 62 & 31 & $11$ &4961&237336&1\\
\bottomrule
\end{tabular}
\end{table}

For example, at $k=12$ the three extra cells in the quadrant are $(1,2),(2,1),(2,2)$. Hence
\[
             A=\binom63+1+3+3=27,\qquad
             C=\binom75+0+1+1=23,\qquad D=3+3+9=15 .
\]

If $r>0$, each added cell with an index 1 attaches directly to the cross. The pair $24$ in the row for $k=4$ attaches to $14$, and $22$ for $k=12$ attaches to $12$. Their transposes attach in the same way.

If $r=0$, Figure~\ref{smallfig} shows the three shapes. For $k=2$ the path of cells $03,13,23,22,32,31,30$ joins the two axes, and $04,40,33$ attach to it. For $k=5$ use the path $02,12,11,21,20$. For $k=10$ the remaining cells attach by the two paths starting at $22$ and ending at $24,42$. In each case the quadrant meets both axes along edges, so the reflected shape is connected.

\begin{figure}[htbp]
\centering
\begin{minipage}[b]{.30\linewidth}\centering
\crossfig{.26cm}{0}{0/3,0/4,1/3,2/2,2/3,3/3}\\[3pt]
$k=2$
\end{minipage}
\begin{minipage}[b]{.30\linewidth}\centering
\crossfig{.36cm}{0}{0/2,1/1,1/2}\\[3pt]
$k=5$
\end{minipage}
\begin{minipage}[b]{.30\linewidth}\centering
\crossfig{.26cm}{0}{0/2,1/1,1/2,2/2,2/3,2/4}\\[3pt]
$k=10$
\end{minipage}
\caption{The three constructions with $r=0$. Their areas are 40, 20 and 40, respectively.}\label{smallfig}
\end{figure}

For $|S|=k$ use $2\ZZ^2$ as before. For $k=2,3,4,6,8$ we have $|S|=5k$. We use the lattice
\[
        \Lambda=\{(x,y)\in2\ZZ^2:x+2y\equiv0\pmod5\}.
\]
Its cosets are distinguished by the two parities and $x+2y\bmod5$. All 20 possibilities occur, since adding 2 to $x$ preserves parity and generates all residues modulo 5.

For an integer $i\ge0$ let $e(i)$ be the even member of $\{i,-1-i\}$. Thus $e(i)=i$ for even $i$ and $e(i)=-1-i$ for odd $i$. Counting $e(i)+2e(j)$ modulo 5 for $(i,j)\in S$ gives the following numbers in the order $0,1,2,3,4$.
\[
\begin{array}{c|cc}
 k&A_r&H^*\\ \hline
2&(0,0,0,0,0)&(2,2,2,2,2)\\
3&(1,2,2,3,3)&(2,1,1,0,0)\\
4&(1,3,3,3,3)&(3,1,1,1,1)\\
6&(5,5,5,5,5)&(1,1,1,1,1)\\
8&(5,6,6,7,7)&(3,2,2,1,1)
\end{array}
\]
The two columns sum to $(k,k,k,k,k)$ in each row. Replacing an even coordinate by the odd one changes it from $e$ to $-1-e$. Simultaneous sign change and addition of constants preserve uniformity. For one sign change, use the symmetry of $S$ and
\[
          e(i)-2e(j)\equiv -2\big(e(j)+2e(i)\big)\pmod5 .
\]
Thus each coset of $\Lambda$ contains $k$ cell indices. Translating by $\Lambda$ gives a $k$-fold tiling.

\subsubsection{The odd primes}
We now check the condition of Proposition~\ref{criterion} for each row of Table~\ref{smalltab}. If $p\ge7$ divides $k$ in the table, then $p=7,11,13$ or $31$. In each case $A\ne0$ modulo $p$. The only prime in the list congruent to 1 modulo 4 is 13. For $k=13$ we have $L\equiv10\pmod{13}$. Lemma~\ref{tests}(i) excludes all these primes.

For $p=3$, $A$ vanishes modulo 3 only for $k=12,24$ among the rows divisible by 3. Then $(C,D)$ equals $(2,0)$ or $(2,1)$ modulo 3. By Lemma~\ref{tests}(ii) only $q=3$ remains. Using \eqref{crossformula} with $F_i(\zeta)$ repeating as $1,-2,1$ gives
\[
\begin{array}{c|rrrrrrrr}
 k&3&6&9&12&15&18&24&36\\ \hline
 Q(\zeta,1)&3&9&3&3&3&3&6&12\\
 Q(\zeta,\zeta)&-9&-3&-3&-6&9&-3&-3&-3
\end{array}
\]
and none of these values is zero.

For $p=5$ the corresponding entries are
\[
 \begin{array}{c|rrrr}
 k&5&10&15&20\\ \hline
 A\bmod5&3&3&2&1\\
 L\bmod5&0&1&4&3\\
 Q(\zeta,\zeta^2)\ (q=5)&5&5&-5&5
 \end{array}
\]
where the last row uses the order 5 evaluation in Section~\ref{general}. For $q=5$ only $j=2$ needs checking by Lemma~\ref{tests}(i). For $q\ge25$ the same lemma leaves only $k=5$. In this row \eqref{expansion} gives exactly
\[
       Q(z,z^j)=5+8(u+v)+2(u^2+v^2)+7uv+u^2v+uv^2.
\]
Substitution of \eqref{five} modulo 5 gives $3(c+1)u^3+(3c+1)u^4$ modulo $u^5$. These two coefficients cannot both vanish. Again $8<\varphi(q)$, as required.

\subsubsection{The prime 2}
For each even $k$ in Table~\ref{smalltab}, $D$ is odd except when $k=10$. Whenever $A$ is even, $C$ is odd. Lemma~\ref{tests}(iii) therefore excludes $q\ge16$ except possibly when $k=10$ and $j$ is odd.

For $k=10$, reducing \eqref{crossformula} modulo 2 and keeping terms through degree four gives
\[
                  (u+v)+(u^2+v^2)+(u^4+v^4)+u^2v^2.
\]
For example, this follows by using $F_1=1+u$, $F_2=1+u+u^2$, $F_3=1+u^2+u^3$ and $F_4=1+u^2+u^3+u^4$ modulo 2. By \eqref{vrec}, modulo 2 each power of $u$ in $v_j$ has exponent of the same parity as $j$. For odd $j$ we may therefore write $v_j=u+cu^3+O(u^5)$ with $c\in\FF_2$. Substitution gives $cu^3+u^4$ modulo $u^5$. This excludes $q\ge32$ since $\varphi(q)\ge16$.

We give the remaining evaluations in Table~\ref{lowtab}. For $q=2,4$ the values are integers. To shorten the order 8 calculation, we work modulo 73. If \eqref{slope} holds, then $\Phi_q$ divides the Laurent polynomial $Q(z,z^j)$, so it vanishes modulo any prime at any nonzero root of $\Phi_q$ in that field. Since $10^4\equiv-1\pmod{73}$, it suffices for $q=8$ to evaluate $Q(10,10^j)$ modulo 73.

The entries can be obtained directly from \eqref{crossformula}. For $x=\zeta^j$ in the first two groups of columns or $x=10^j$ in the last group, put $t=x+x^{-1}$. Use
\[
         F_0(x)=1,\quad F_1(x)=t-1,\quad
         F_{i+1}(x)=tF_i(x)-F_{i-1}(x),\quad
         B_r(x)=\sum_{i=0}^{r-1} F_i(x).
\]
For the five columns modulo 73 the values of $t$ are $2,32,0,-32,-2$. If $x^8=1$ and $x\ne-1$, then $F_{i+8}(x)=F_i(x)$ by $(1+x)F_i(x)=x^{i+1}+x^{-i}$. For $x=-1$ use $F_i(-1)=(-1)^i(2i+1)$.

\begin{table}[htbp]
\centering
\caption{The values of $Q(\zeta,\zeta^j)$ at orders 2 and 4 and the residues of $Q(10,10^j)$ modulo 73 at order 8. The headings in the second row are the exponents $j$.}\label{lowtab}
\small
\begin{tabular}{@{}r@{\qquad}rr@{\qquad}rrr@{\qquad}rrrrr@{}}
\toprule
&\multicolumn{2}{c}{$q=2$}&\multicolumn{3}{c}{$q=4$}&\multicolumn{5}{c}{$q=8$}\\
\cmidrule(r){2-3}\cmidrule(r){4-6}\cmidrule{7-11}
$k$&0&1&0&1&2&0&1&2&3&4\\\midrule
2&$-10$&50&4&2&8&39&9&32&69&69\\
4&40&$-20$&2&$-4$&$-18$&23&33&52&67&1\\
6&10&70&8&6&28&20&57&63&65&57\\
8&$-40$&120&12&$-4$&4&65&71&62&2&45\\
10&22&34&$-4$&$-2$&8&52&62&54&71&48\\
12&16&4&2&4&$-2$&45&58&30&71&23\\
14&10&22&4&$-2$&8&36&9&39&69&58\\
16&16&$-32$&4&$-4$&$-4$&66&20&71&71&48\\
18&6&$-86$&4&2&$-16$&27&35&52&69&62\\
20&8&$-116$&2&4&$-18$&27&11&52&71&18\\
22&$-22$&78&8&$-2$&4&31&64&30&69&44\\
24&8&$-120$&4&4&$-20$&61&2&11&71&48\\
36&32&12&14&4&18&48&62&43&2&26\\
62&58&70&28&$-2$&32&60&9&39&69&9\\
\bottomrule
\end{tabular}
\end{table}

For instance, if $k=14$ and $j=1$ in the last group, then $r=7$, $H=\{(1,1)\}$, $B_7(10)=-1$ and $F_1(10)=31$ modulo 73. Hence
\[
                  Q(10,10)\equiv 2(-1)-1+31^2\equiv9\pmod{73}.
\]
All entries in Table~\ref{lowtab} are nonzero. Finally, for $k=10$, $q=16$ and odd $j$, use $8^8\equiv-1\pmod{97}$. The same recurrence gives
\[
 \begin{array}{c|rrrr}
 j&1&3&5&7\\ \hline
 Q(8,8^j)\bmod97&40&56&49&32 .
 \end{array}
\]
This completes the exclusion of all prime-power zeros required by Proposition~\ref{criterion}.

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
For every $k$ in Table~\ref{smalltab} we have constructed a connected polyomino $P(S)$ with a $k$-fold tiling. Since $k\mid |S|$, Proposition~\ref{criterion} gives $\tf(P(S))=k\ZZp$. Its area is $4|S|$, which is $20k$ in the five specified cases and $4k$ otherwise. These rows and \eqref{families} cover all $k\ge2$.
\end{proof}

\FloatBarrier

\section{Polyominoes of Minimum Area for All Large Levels}\label{sec:large}
For Theorem~\ref{eventual} we seek a tile of exactly $k$ cells. The translates by $\ZZ^2$ already give a $k$-fold tiling. It remains to force every level to be divisible by $k$.

A cell set invariant under signed coordinate permutations is a union of orbits of sizes 4 and 8, with the possible addition of the origin. To reach areas congruent to 2 or 3 modulo 4 we retain this symmetry in a common factor $Q$ with signed coefficients. Multiplication by $X+X^{-1}-1$ preserves the sum of the coefficients. We choose $Q$ so that the product has coefficients 0 and 1 and connected support.

\subsection{Eight families}
We specify $Q_n(X,Y)=\sum_{x,y}c_n(x,y)X^xY^y$ by a square matrix, a list of end rows, and the integer $n$. We shall use $n\ge10$. A word gives successive entries starting with column 0. In a matrix, read the words from left to right and then from top to bottom, starting with row 0. The letters \texttt{a} and \texttt{b} in a word stand for $-1$ and $-2$, respectively.
\begin{center}
\small
\begin{tabular}{@{}cc l r@{}}
\toprule
Matrix & Last index $m$ & Rows of the matrix & Sum after reflection\\
\midrule
U&4&\texttt{00101 01111 11101 01001 11110}&56\\
V&3&\texttt{1111 1101 1011 1111}&41\\[2pt]
A&8&\texttt{ba1221001 a01111001 111001111}&170\\
&&\texttt{210a01221 210011110 111110000}&\\
&&\texttt{001210000 001210000 111100000}&\\[2pt]
B&8&\texttt{ba1221001 a01111001 111001111}&182\\
&&\texttt{210a01221 210011111 111111000}&\\
&&\texttt{001210000 001210000 111110000}&\\[2pt]
C&7&\texttt{a0221001 00111001 21001111 210a0221}&139\\
&&\texttt{11100110 00121000 00121000 11110000}&\\
\bottomrule
\end{tabular}
\end{center}
Write $T$ for the selected matrix. It is symmetric. Set $d=0$ for U or V and $d=1$ for A, B or C. For a point $(x,y)\in\ZZ^2$ put $i=\max(|x|,|y|)$ and $j=\min(|x|,|y|)$. Let $E_\ell$ be the $\ell$th word of the chosen end list, starting with $\ell=1$. Missing entries and missing words have value zero. For $n>m$ define
\[
 c_n(x,y)=
 \begin{cases}
    T_{ij} & i\le m,\\
    \mathbf 1_{\{j\le d\}} & m<i\le n,\\
    E_{i-n}(j) & i>n .
 \end{cases}
\]
\begin{center}
\small
\begin{tabular}{@{}cl r@{}}
\toprule
End & Words & Contribution\\
\midrule
0 & empty &0\\
1 & \texttt{111110 001221 001221 000111} &156\\
2 & \texttt{111000 111000 111110 001221 001221 001110} &196\\
3 & \texttt{111110 001221 001221 001111} &164\\
4 & \texttt{1110000 1110000 1111100 0001210 0001221 0001111} &188\\
5 & \texttt{111110 001221 001221 001110} &156\\
6 & \texttt{111110 001221 001221 000110} &148\\
\bottomrule
\end{tabular}
\end{center}
A label such as A1 specifies matrix A and end 1. For U0 and V0 take the cell polynomial $M=Q_n$. In all other cases put
\[
                     M=(X+X^{-1}-1)Q_n.
\]
In either case $Q_n$ is unchanged by interchanging $X,Y$ or inverting either one. Therefore $Q_n$ divides every grid orientation of $M$. For the second choice the two possible cofactors are $X+X^{-1}-1$ and $Y+Y^{-1}-1$. Both have value 1 at $(1,1)$.

Figure~\ref{signed} illustrates the effect of the multiplication. A negative coefficient in the center of $Q_n$ permits a configuration of cells whose horizontal and vertical orientations differ.
\begin{figure}[htbp]
\centering
\begin{tabular}{@{}c@{\qquad}c@{}}
\begin{tikzpicture}[x=0.216cm,y=0.216cm]
\path[fill=minustwo,draw=white,line width=.20pt] (0,0) rectangle ++(1,1);
\path[fill=minusone,draw=white,line width=.20pt] (-3,-3) rectangle ++(1,1) (-3,3) rectangle ++(1,1) (-1,0) rectangle ++(1,1) (0,-1) rectangle ++(1,1) (0,1) rectangle ++(1,1) (1,0) rectangle ++(1,1) (3,-3) rectangle ++(1,1) (3,3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-14,-5) rectangle ++(1,1) (-14,-4) rectangle ++(1,1) (-14,-3) rectangle ++(1,1) (-14,3) rectangle ++(1,1) (-14,4) rectangle ++(1,1) (-14,5) rectangle ++(1,1) (-13,-5) rectangle ++(1,1) (-13,-2) rectangle ++(1,1) (-13,2) rectangle ++(1,1) (-13,5) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-12,-5) rectangle ++(1,1) (-12,-2) rectangle ++(1,1) (-12,2) rectangle ++(1,1) (-12,5) rectangle ++(1,1) (-11,-4) rectangle ++(1,1) (-11,-3) rectangle ++(1,1) (-11,-2) rectangle ++(1,1) (-11,-1) rectangle ++(1,1) (-11,0) rectangle ++(1,1) (-11,1) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-11,2) rectangle ++(1,1) (-11,3) rectangle ++(1,1) (-11,4) rectangle ++(1,1) (-10,-1) rectangle ++(1,1) (-10,0) rectangle ++(1,1) (-10,1) rectangle ++(1,1) (-9,-1) rectangle ++(1,1) (-9,0) rectangle ++(1,1) (-9,1) rectangle ++(1,1) (-8,-3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-8,-2) rectangle ++(1,1) (-8,-1) rectangle ++(1,1) (-8,0) rectangle ++(1,1) (-8,1) rectangle ++(1,1) (-8,2) rectangle ++(1,1) (-8,3) rectangle ++(1,1) (-7,-4) rectangle ++(1,1) (-7,-2) rectangle ++(1,1) (-7,2) rectangle ++(1,1) (-7,4) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-6,-4) rectangle ++(1,1) (-6,-2) rectangle ++(1,1) (-6,2) rectangle ++(1,1) (-6,4) rectangle ++(1,1) (-5,-14) rectangle ++(1,1) (-5,-13) rectangle ++(1,1) (-5,-12) rectangle ++(1,1) (-5,-4) rectangle ++(1,1) (-5,-3) rectangle ++(1,1) (-5,-2) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-5,-1) rectangle ++(1,1) (-5,0) rectangle ++(1,1) (-5,1) rectangle ++(1,1) (-5,2) rectangle ++(1,1) (-5,3) rectangle ++(1,1) (-5,4) rectangle ++(1,1) (-5,12) rectangle ++(1,1) (-5,13) rectangle ++(1,1) (-5,14) rectangle ++(1,1) (-4,-14) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-4,-11) rectangle ++(1,1) (-4,-7) rectangle ++(1,1) (-4,-6) rectangle ++(1,1) (-4,-5) rectangle ++(1,1) (-4,-4) rectangle ++(1,1) (-4,-1) rectangle ++(1,1) (-4,1) rectangle ++(1,1) (-4,4) rectangle ++(1,1) (-4,5) rectangle ++(1,1) (-4,6) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-4,7) rectangle ++(1,1) (-4,11) rectangle ++(1,1) (-4,14) rectangle ++(1,1) (-3,-14) rectangle ++(1,1) (-3,-11) rectangle ++(1,1) (-3,-8) rectangle ++(1,1) (-3,-5) rectangle ++(1,1) (-3,-1) rectangle ++(1,1) (-3,1) rectangle ++(1,1) (-3,5) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-3,8) rectangle ++(1,1) (-3,11) rectangle ++(1,1) (-3,14) rectangle ++(1,1) (-2,-13) rectangle ++(1,1) (-2,-12) rectangle ++(1,1) (-2,-11) rectangle ++(1,1) (-2,-8) rectangle ++(1,1) (-2,-7) rectangle ++(1,1) (-2,-6) rectangle ++(1,1) (-2,-5) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-2,-2) rectangle ++(1,1) (-2,-1) rectangle ++(1,1) (-2,0) rectangle ++(1,1) (-2,1) rectangle ++(1,1) (-2,2) rectangle ++(1,1) (-2,5) rectangle ++(1,1) (-2,6) rectangle ++(1,1) (-2,7) rectangle ++(1,1) (-2,8) rectangle ++(1,1) (-2,11) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-2,12) rectangle ++(1,1) (-2,13) rectangle ++(1,1) (-1,-11) rectangle ++(1,1) (-1,-10) rectangle ++(1,1) (-1,-9) rectangle ++(1,1) (-1,-8) rectangle ++(1,1) (-1,-5) rectangle ++(1,1) (-1,-4) rectangle ++(1,1) (-1,-3) rectangle ++(1,1) (-1,-2) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-1,2) rectangle ++(1,1) (-1,3) rectangle ++(1,1) (-1,4) rectangle ++(1,1) (-1,5) rectangle ++(1,1) (-1,8) rectangle ++(1,1) (-1,9) rectangle ++(1,1) (-1,10) rectangle ++(1,1) (-1,11) rectangle ++(1,1) (0,-11) rectangle ++(1,1) (0,-10) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (0,-9) rectangle ++(1,1) (0,-8) rectangle ++(1,1) (0,-5) rectangle ++(1,1) (0,-2) rectangle ++(1,1) (0,2) rectangle ++(1,1) (0,5) rectangle ++(1,1) (0,8) rectangle ++(1,1) (0,9) rectangle ++(1,1) (0,10) rectangle ++(1,1) (0,11) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (1,-11) rectangle ++(1,1) (1,-10) rectangle ++(1,1) (1,-9) rectangle ++(1,1) (1,-8) rectangle ++(1,1) (1,-5) rectangle ++(1,1) (1,-4) rectangle ++(1,1) (1,-3) rectangle ++(1,1) (1,-2) rectangle ++(1,1) (1,2) rectangle ++(1,1) (1,3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (1,4) rectangle ++(1,1) (1,5) rectangle ++(1,1) (1,8) rectangle ++(1,1) (1,9) rectangle ++(1,1) (1,10) rectangle ++(1,1) (1,11) rectangle ++(1,1) (2,-13) rectangle ++(1,1) (2,-12) rectangle ++(1,1) (2,-11) rectangle ++(1,1) (2,-8) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (2,-7) rectangle ++(1,1) (2,-6) rectangle ++(1,1) (2,-5) rectangle ++(1,1) (2,-2) rectangle ++(1,1) (2,-1) rectangle ++(1,1) (2,0) rectangle ++(1,1) (2,1) rectangle ++(1,1) (2,2) rectangle ++(1,1) (2,5) rectangle ++(1,1) (2,6) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (2,7) rectangle ++(1,1) (2,8) rectangle ++(1,1) (2,11) rectangle ++(1,1) (2,12) rectangle ++(1,1) (2,13) rectangle ++(1,1) (3,-14) rectangle ++(1,1) (3,-11) rectangle ++(1,1) (3,-8) rectangle ++(1,1) (3,-5) rectangle ++(1,1) (3,-1) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (3,1) rectangle ++(1,1) (3,5) rectangle ++(1,1) (3,8) rectangle ++(1,1) (3,11) rectangle ++(1,1) (3,14) rectangle ++(1,1) (4,-14) rectangle ++(1,1) (4,-11) rectangle ++(1,1) (4,-7) rectangle ++(1,1) (4,-6) rectangle ++(1,1) (4,-5) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (4,-4) rectangle ++(1,1) (4,-1) rectangle ++(1,1) (4,1) rectangle ++(1,1) (4,4) rectangle ++(1,1) (4,5) rectangle ++(1,1) (4,6) rectangle ++(1,1) (4,7) rectangle ++(1,1) (4,11) rectangle ++(1,1) (4,14) rectangle ++(1,1) (5,-14) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (5,-13) rectangle ++(1,1) (5,-12) rectangle ++(1,1) (5,-4) rectangle ++(1,1) (5,-3) rectangle ++(1,1) (5,-2) rectangle ++(1,1) (5,-1) rectangle ++(1,1) (5,0) rectangle ++(1,1) (5,1) rectangle ++(1,1) (5,2) rectangle ++(1,1) (5,3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (5,4) rectangle ++(1,1) (5,12) rectangle ++(1,1) (5,13) rectangle ++(1,1) (5,14) rectangle ++(1,1) (6,-4) rectangle ++(1,1) (6,-2) rectangle ++(1,1) (6,2) rectangle ++(1,1) (6,4) rectangle ++(1,1) (7,-4) rectangle ++(1,1) (7,-2) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (7,2) rectangle ++(1,1) (7,4) rectangle ++(1,1) (8,-3) rectangle ++(1,1) (8,-2) rectangle ++(1,1) (8,-1) rectangle ++(1,1) (8,0) rectangle ++(1,1) (8,1) rectangle ++(1,1) (8,2) rectangle ++(1,1) (8,3) rectangle ++(1,1) (9,-1) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (9,0) rectangle ++(1,1) (9,1) rectangle ++(1,1) (10,-1) rectangle ++(1,1) (10,0) rectangle ++(1,1) (10,1) rectangle ++(1,1) (11,-4) rectangle ++(1,1) (11,-3) rectangle ++(1,1) (11,-2) rectangle ++(1,1) (11,-1) rectangle ++(1,1) (11,0) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (11,1) rectangle ++(1,1) (11,2) rectangle ++(1,1) (11,3) rectangle ++(1,1) (11,4) rectangle ++(1,1) (12,-5) rectangle ++(1,1) (12,-2) rectangle ++(1,1) (12,2) rectangle ++(1,1) (12,5) rectangle ++(1,1) (13,-5) rectangle ++(1,1) (13,-2) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (13,2) rectangle ++(1,1) (13,5) rectangle ++(1,1) (14,-5) rectangle ++(1,1) (14,-4) rectangle ++(1,1) (14,-3) rectangle ++(1,1) (14,3) rectangle ++(1,1) (14,4) rectangle ++(1,1) (14,5) rectangle ++(1,1);
\path[fill=plustwo,draw=white,line width=.20pt] (-13,-4) rectangle ++(1,1) (-13,-3) rectangle ++(1,1) (-13,3) rectangle ++(1,1) (-13,4) rectangle ++(1,1) (-12,-4) rectangle ++(1,1) (-12,-3) rectangle ++(1,1) (-12,3) rectangle ++(1,1) (-12,4) rectangle ++(1,1) (-7,-3) rectangle ++(1,1) (-7,3) rectangle ++(1,1);
\path[fill=plustwo,draw=white,line width=.20pt] (-6,-3) rectangle ++(1,1) (-6,3) rectangle ++(1,1) (-4,-13) rectangle ++(1,1) (-4,-12) rectangle ++(1,1) (-4,0) rectangle ++(1,1) (-4,12) rectangle ++(1,1) (-4,13) rectangle ++(1,1) (-3,-13) rectangle ++(1,1) (-3,-12) rectangle ++(1,1) (-3,-7) rectangle ++(1,1);
\path[fill=plustwo,draw=white,line width=.20pt] (-3,-6) rectangle ++(1,1) (-3,0) rectangle ++(1,1) (-3,6) rectangle ++(1,1) (-3,7) rectangle ++(1,1) (-3,12) rectangle ++(1,1) (-3,13) rectangle ++(1,1) (0,-4) rectangle ++(1,1) (0,-3) rectangle ++(1,1) (0,3) rectangle ++(1,1) (0,4) rectangle ++(1,1);
\path[fill=plustwo,draw=white,line width=.20pt] (3,-13) rectangle ++(1,1) (3,-12) rectangle ++(1,1) (3,-7) rectangle ++(1,1) (3,-6) rectangle ++(1,1) (3,0) rectangle ++(1,1) (3,6) rectangle ++(1,1) (3,7) rectangle ++(1,1) (3,12) rectangle ++(1,1) (3,13) rectangle ++(1,1) (4,-13) rectangle ++(1,1);
\path[fill=plustwo,draw=white,line width=.20pt] (4,-12) rectangle ++(1,1) (4,0) rectangle ++(1,1) (4,12) rectangle ++(1,1) (4,13) rectangle ++(1,1) (6,-3) rectangle ++(1,1) (6,3) rectangle ++(1,1) (7,-3) rectangle ++(1,1) (7,3) rectangle ++(1,1) (12,-4) rectangle ++(1,1) (12,-3) rectangle ++(1,1);
\path[fill=plustwo,draw=white,line width=.20pt] (12,3) rectangle ++(1,1) (12,4) rectangle ++(1,1) (13,-4) rectangle ++(1,1) (13,-3) rectangle ++(1,1) (13,3) rectangle ++(1,1) (13,4) rectangle ++(1,1);
\end{tikzpicture} & \begin{tikzpicture}[x=0.216cm,y=0.216cm]
\path[fill=plusone,draw=white,line width=.20pt] (-15,-5) rectangle ++(1,1) (-15,-4) rectangle ++(1,1) (-15,-3) rectangle ++(1,1) (-15,3) rectangle ++(1,1) (-15,4) rectangle ++(1,1) (-15,5) rectangle ++(1,1) (-14,-4) rectangle ++(1,1) (-14,-3) rectangle ++(1,1) (-14,-2) rectangle ++(1,1) (-14,2) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-14,3) rectangle ++(1,1) (-14,4) rectangle ++(1,1) (-13,-5) rectangle ++(1,1) (-13,-4) rectangle ++(1,1) (-13,-3) rectangle ++(1,1) (-13,3) rectangle ++(1,1) (-13,4) rectangle ++(1,1) (-13,5) rectangle ++(1,1) (-12,-4) rectangle ++(1,1) (-12,-3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-12,-2) rectangle ++(1,1) (-12,-1) rectangle ++(1,1) (-12,0) rectangle ++(1,1) (-12,1) rectangle ++(1,1) (-12,2) rectangle ++(1,1) (-12,3) rectangle ++(1,1) (-12,4) rectangle ++(1,1) (-11,-5) rectangle ++(1,1) (-11,-4) rectangle ++(1,1) (-11,-3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-11,3) rectangle ++(1,1) (-11,4) rectangle ++(1,1) (-11,5) rectangle ++(1,1) (-10,-4) rectangle ++(1,1) (-10,-3) rectangle ++(1,1) (-10,-2) rectangle ++(1,1) (-10,-1) rectangle ++(1,1) (-10,0) rectangle ++(1,1) (-10,1) rectangle ++(1,1) (-10,2) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-10,3) rectangle ++(1,1) (-10,4) rectangle ++(1,1) (-9,-3) rectangle ++(1,1) (-9,-2) rectangle ++(1,1) (-9,-1) rectangle ++(1,1) (-9,0) rectangle ++(1,1) (-9,1) rectangle ++(1,1) (-9,2) rectangle ++(1,1) (-9,3) rectangle ++(1,1) (-8,-4) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-8,-3) rectangle ++(1,1) (-8,3) rectangle ++(1,1) (-8,4) rectangle ++(1,1) (-7,-3) rectangle ++(1,1) (-7,-2) rectangle ++(1,1) (-7,-1) rectangle ++(1,1) (-7,0) rectangle ++(1,1) (-7,1) rectangle ++(1,1) (-7,2) rectangle ++(1,1) (-7,3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-6,-14) rectangle ++(1,1) (-6,-13) rectangle ++(1,1) (-6,-12) rectangle ++(1,1) (-6,-4) rectangle ++(1,1) (-6,-3) rectangle ++(1,1) (-6,-2) rectangle ++(1,1) (-6,-1) rectangle ++(1,1) (-6,0) rectangle ++(1,1) (-6,1) rectangle ++(1,1) (-6,2) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-6,3) rectangle ++(1,1) (-6,4) rectangle ++(1,1) (-6,12) rectangle ++(1,1) (-6,13) rectangle ++(1,1) (-6,14) rectangle ++(1,1) (-5,-13) rectangle ++(1,1) (-5,-12) rectangle ++(1,1) (-5,-11) rectangle ++(1,1) (-5,-7) rectangle ++(1,1) (-5,-6) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-5,-5) rectangle ++(1,1) (-5,-4) rectangle ++(1,1) (-5,-3) rectangle ++(1,1) (-5,0) rectangle ++(1,1) (-5,3) rectangle ++(1,1) (-5,4) rectangle ++(1,1) (-5,5) rectangle ++(1,1) (-5,6) rectangle ++(1,1) (-5,7) rectangle ++(1,1) (-5,11) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-5,12) rectangle ++(1,1) (-5,13) rectangle ++(1,1) (-4,-14) rectangle ++(1,1) (-4,-13) rectangle ++(1,1) (-4,-12) rectangle ++(1,1) (-4,-8) rectangle ++(1,1) (-4,-7) rectangle ++(1,1) (-4,-6) rectangle ++(1,1) (-4,-2) rectangle ++(1,1) (-4,-1) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-4,0) rectangle ++(1,1) (-4,1) rectangle ++(1,1) (-4,2) rectangle ++(1,1) (-4,6) rectangle ++(1,1) (-4,7) rectangle ++(1,1) (-4,8) rectangle ++(1,1) (-4,12) rectangle ++(1,1) (-4,13) rectangle ++(1,1) (-4,14) rectangle ++(1,1) (-3,-13) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-3,-12) rectangle ++(1,1) (-3,-11) rectangle ++(1,1) (-3,-5) rectangle ++(1,1) (-3,-4) rectangle ++(1,1) (-3,-3) rectangle ++(1,1) (-3,-2) rectangle ++(1,1) (-3,-1) rectangle ++(1,1) (-3,0) rectangle ++(1,1) (-3,1) rectangle ++(1,1) (-3,2) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-3,3) rectangle ++(1,1) (-3,4) rectangle ++(1,1) (-3,5) rectangle ++(1,1) (-3,11) rectangle ++(1,1) (-3,12) rectangle ++(1,1) (-3,13) rectangle ++(1,1) (-2,-14) rectangle ++(1,1) (-2,-13) rectangle ++(1,1) (-2,-12) rectangle ++(1,1) (-2,-11) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-2,-10) rectangle ++(1,1) (-2,-9) rectangle ++(1,1) (-2,-8) rectangle ++(1,1) (-2,-7) rectangle ++(1,1) (-2,-6) rectangle ++(1,1) (-2,-5) rectangle ++(1,1) (-2,-4) rectangle ++(1,1) (-2,4) rectangle ++(1,1) (-2,5) rectangle ++(1,1) (-2,6) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-2,7) rectangle ++(1,1) (-2,8) rectangle ++(1,1) (-2,9) rectangle ++(1,1) (-2,10) rectangle ++(1,1) (-2,11) rectangle ++(1,1) (-2,12) rectangle ++(1,1) (-2,13) rectangle ++(1,1) (-2,14) rectangle ++(1,1) (-1,-13) rectangle ++(1,1) (-1,-12) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-1,-11) rectangle ++(1,1) (-1,-8) rectangle ++(1,1) (-1,-7) rectangle ++(1,1) (-1,-6) rectangle ++(1,1) (-1,-5) rectangle ++(1,1) (-1,-4) rectangle ++(1,1) (-1,-3) rectangle ++(1,1) (-1,-2) rectangle ++(1,1) (-1,2) rectangle ++(1,1) (-1,3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (-1,4) rectangle ++(1,1) (-1,5) rectangle ++(1,1) (-1,6) rectangle ++(1,1) (-1,7) rectangle ++(1,1) (-1,8) rectangle ++(1,1) (-1,11) rectangle ++(1,1) (-1,12) rectangle ++(1,1) (-1,13) rectangle ++(1,1) (0,-11) rectangle ++(1,1) (0,-10) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (0,-9) rectangle ++(1,1) (0,-8) rectangle ++(1,1) (0,-5) rectangle ++(1,1) (0,-2) rectangle ++(1,1) (0,-1) rectangle ++(1,1) (0,1) rectangle ++(1,1) (0,2) rectangle ++(1,1) (0,5) rectangle ++(1,1) (0,8) rectangle ++(1,1) (0,9) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (0,10) rectangle ++(1,1) (0,11) rectangle ++(1,1) (1,-13) rectangle ++(1,1) (1,-12) rectangle ++(1,1) (1,-11) rectangle ++(1,1) (1,-8) rectangle ++(1,1) (1,-7) rectangle ++(1,1) (1,-6) rectangle ++(1,1) (1,-5) rectangle ++(1,1) (1,-4) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (1,-3) rectangle ++(1,1) (1,-2) rectangle ++(1,1) (1,2) rectangle ++(1,1) (1,3) rectangle ++(1,1) (1,4) rectangle ++(1,1) (1,5) rectangle ++(1,1) (1,6) rectangle ++(1,1) (1,7) rectangle ++(1,1) (1,8) rectangle ++(1,1) (1,11) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (1,12) rectangle ++(1,1) (1,13) rectangle ++(1,1) (2,-14) rectangle ++(1,1) (2,-13) rectangle ++(1,1) (2,-12) rectangle ++(1,1) (2,-11) rectangle ++(1,1) (2,-10) rectangle ++(1,1) (2,-9) rectangle ++(1,1) (2,-8) rectangle ++(1,1) (2,-7) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (2,-6) rectangle ++(1,1) (2,-5) rectangle ++(1,1) (2,-4) rectangle ++(1,1) (2,4) rectangle ++(1,1) (2,5) rectangle ++(1,1) (2,6) rectangle ++(1,1) (2,7) rectangle ++(1,1) (2,8) rectangle ++(1,1) (2,9) rectangle ++(1,1) (2,10) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (2,11) rectangle ++(1,1) (2,12) rectangle ++(1,1) (2,13) rectangle ++(1,1) (2,14) rectangle ++(1,1) (3,-13) rectangle ++(1,1) (3,-12) rectangle ++(1,1) (3,-11) rectangle ++(1,1) (3,-5) rectangle ++(1,1) (3,-4) rectangle ++(1,1) (3,-3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (3,-2) rectangle ++(1,1) (3,-1) rectangle ++(1,1) (3,0) rectangle ++(1,1) (3,1) rectangle ++(1,1) (3,2) rectangle ++(1,1) (3,3) rectangle ++(1,1) (3,4) rectangle ++(1,1) (3,5) rectangle ++(1,1) (3,11) rectangle ++(1,1) (3,12) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (3,13) rectangle ++(1,1) (4,-14) rectangle ++(1,1) (4,-13) rectangle ++(1,1) (4,-12) rectangle ++(1,1) (4,-8) rectangle ++(1,1) (4,-7) rectangle ++(1,1) (4,-6) rectangle ++(1,1) (4,-2) rectangle ++(1,1) (4,-1) rectangle ++(1,1) (4,0) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (4,1) rectangle ++(1,1) (4,2) rectangle ++(1,1) (4,6) rectangle ++(1,1) (4,7) rectangle ++(1,1) (4,8) rectangle ++(1,1) (4,12) rectangle ++(1,1) (4,13) rectangle ++(1,1) (4,14) rectangle ++(1,1) (5,-13) rectangle ++(1,1) (5,-12) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (5,-11) rectangle ++(1,1) (5,-7) rectangle ++(1,1) (5,-6) rectangle ++(1,1) (5,-5) rectangle ++(1,1) (5,-4) rectangle ++(1,1) (5,-3) rectangle ++(1,1) (5,0) rectangle ++(1,1) (5,3) rectangle ++(1,1) (5,4) rectangle ++(1,1) (5,5) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (5,6) rectangle ++(1,1) (5,7) rectangle ++(1,1) (5,11) rectangle ++(1,1) (5,12) rectangle ++(1,1) (5,13) rectangle ++(1,1) (6,-14) rectangle ++(1,1) (6,-13) rectangle ++(1,1) (6,-12) rectangle ++(1,1) (6,-4) rectangle ++(1,1) (6,-3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (6,-2) rectangle ++(1,1) (6,-1) rectangle ++(1,1) (6,0) rectangle ++(1,1) (6,1) rectangle ++(1,1) (6,2) rectangle ++(1,1) (6,3) rectangle ++(1,1) (6,4) rectangle ++(1,1) (6,12) rectangle ++(1,1) (6,13) rectangle ++(1,1) (6,14) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (7,-3) rectangle ++(1,1) (7,-2) rectangle ++(1,1) (7,-1) rectangle ++(1,1) (7,0) rectangle ++(1,1) (7,1) rectangle ++(1,1) (7,2) rectangle ++(1,1) (7,3) rectangle ++(1,1) (8,-4) rectangle ++(1,1) (8,-3) rectangle ++(1,1) (8,3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (8,4) rectangle ++(1,1) (9,-3) rectangle ++(1,1) (9,-2) rectangle ++(1,1) (9,-1) rectangle ++(1,1) (9,0) rectangle ++(1,1) (9,1) rectangle ++(1,1) (9,2) rectangle ++(1,1) (9,3) rectangle ++(1,1) (10,-4) rectangle ++(1,1) (10,-3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (10,-2) rectangle ++(1,1) (10,-1) rectangle ++(1,1) (10,0) rectangle ++(1,1) (10,1) rectangle ++(1,1) (10,2) rectangle ++(1,1) (10,3) rectangle ++(1,1) (10,4) rectangle ++(1,1) (11,-5) rectangle ++(1,1) (11,-4) rectangle ++(1,1) (11,-3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (11,3) rectangle ++(1,1) (11,4) rectangle ++(1,1) (11,5) rectangle ++(1,1) (12,-4) rectangle ++(1,1) (12,-3) rectangle ++(1,1) (12,-2) rectangle ++(1,1) (12,-1) rectangle ++(1,1) (12,0) rectangle ++(1,1) (12,1) rectangle ++(1,1) (12,2) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (12,3) rectangle ++(1,1) (12,4) rectangle ++(1,1) (13,-5) rectangle ++(1,1) (13,-4) rectangle ++(1,1) (13,-3) rectangle ++(1,1) (13,3) rectangle ++(1,1) (13,4) rectangle ++(1,1) (13,5) rectangle ++(1,1) (14,-4) rectangle ++(1,1) (14,-3) rectangle ++(1,1);
\path[fill=plusone,draw=white,line width=.20pt] (14,-2) rectangle ++(1,1) (14,2) rectangle ++(1,1) (14,3) rectangle ++(1,1) (14,4) rectangle ++(1,1) (15,-5) rectangle ++(1,1) (15,-4) rectangle ++(1,1) (15,-3) rectangle ++(1,1) (15,3) rectangle ++(1,1) (15,4) rectangle ++(1,1) (15,5) rectangle ++(1,1);
\end{tikzpicture}\\[-1pt]
\small Signed coefficients of $Q$ & \small The resulting 350 cells of $P$\\
\end{tabular}\\[5pt]
{\footnotesize \swatch{minustwo} $-2$\qquad \swatch{minusone} $-1$\qquad
\swatch{plusone} $1$\qquad \swatch{plustwo} $2$\qquad White denotes zero.}

\caption{Family A1 at $n=10$. The sum on the left is $248+2\cdot56-8-2=350$. Multiplication by $X+X^{-1}-1$ gives the cell set on the right.}\label{signed}
\end{figure}

\subsection{Areas and connectivity}
The reflected sum of a matrix $T$ is
$\sum_{i,j=0}^m(1+\mathbf 1_{i>0})(1+\mathbf 1_{j>0})T_{ij}$.
Every intermediate row $m<i\le n$ contributes $a=4+8d$ to the sum, since there are four axial points and, if $d=1$, eight further points. Each end word $E$ contributes $4E(0)+8\sum_{j>0}E(j)$, as its entries lie strictly before the diagonal. Hence
\[
                  M(1,1)=Q_n(1,1)=an+b ,
\]
where $b$ is the sum of the last columns of the two tables above minus $am$.

\begin{center}
\small
\begin{tabular}{@{}crrrrl@{}}
\toprule
Family & $a$ & $b$ & $n=10$ & $n=11$ & Class of $k$\\
\midrule
U0&4&40&80&84&$0\bmod4$\\
V0&4&29&69&73&$1\bmod4$\\
A1&12&230&350&362&$2\bmod12$\\
B2&12&282&402&414&$6\bmod12$\\
A3&12&238&358&370&$10\bmod12$\\
C4&12&243&363&375&$3\bmod12$\\
C5&12&211&331&343&$7\bmod12$\\
C6&12&203&323&335&$11\bmod12$\\
\bottomrule
\end{tabular}
\end{center}
For instance, C5 has $139+12(n-7)+156=12n+211$ cells. Each residue class modulo 12 occurs in exactly one family. With $n\ge10$ the missing levels $k\ge136$ form six progressions of difference 12. Each ends just before the first available member of its family.
\begin{center}
\small
\begin{tabular}{@{}l|rrrrrr@{}}
$k\bmod12$ &2&6&10&3&7&11\\
First missing &146&138&142&147&139&143\\
Last missing &338&390&346&351&319&311\\
Number &17&22&18&18&16&15\\
\end{tabular}
\end{center}
The six progressions contain $106$ values in all. We treat them in Section~\ref{fixed}.

\smallskip
\noindent\textbf{Geometric verification.}
For each family at $n=10,11$, compute the coefficients of $M$. For $d=1$ the coefficient at $(x,y)$ is
\[
                  c_n(x-1,y)+c_n(x+1,y)-c_n(x,y).
\]
For $d=0$ it is $c_n(x,y)$. All coefficients are 0 or 1. Starting at the least occupied cell in lexicographic order, repeatedly add its occupied edge neighbors and those of every newly reached cell. The resulting counts equal the areas in the tables. The function \texttt{cells} in \texttt{families.py} carries out these checks.

For $n\ge11$ the columns of $Q_n$ at $x=9,10,11$ are identical, supported on $|y|\le d$ with value 1. Indeed $m\le8$ and end words have last index at most 6. The same holds at negative indices and for rows. Increasing $n$ by one duplicates the columns at $\pm10$ and the rows at $\pm10$, shifting the more distant parts outwards. This follows directly from $i=\max(|x|,|y|)$ in the formula for $c_n$.

The same duplication holds for $M$. In the horizontal three-term formula, duplicating the middle of three equal columns duplicates its output and leaves neighboring outputs unchanged up to the shift. Row duplication commutes with that formula. Duplicating a row or column replaces each occupied cell on it by an adjacent pair and preserves all old adjacencies between the resulting sets. This proves connectivity and the zero-one property for every $n\ge10$.

\subsection{A finite test for the orders of the roots}
Write $Q=\sum_{x,y}c(x,y)X^xY^y$ for a polynomial with the eight symmetries of $Q_n$, and let $p\mid Q(1,1)$ be prime, with $Q(1,1)>0$. The argument giving \eqref{slope} and \eqref{power} uses just these symmetries and the integrality of the coefficients. Write $q=p^h$ with $h\ge1$ and $s=q/p$.
For $0\le r<q$ define
\[
  u_r=\sum_{x+jy\equiv r\pmod q} c(x,y).
\]
Write $D_{p,q}(n,j)$, omitting $n$ for a fixed shape, for the length $q-s$ vector with entries
\begin{equation}\label{vec}
                  u_r-u_{q-s+(r\bmod s)}\qquad(0\le r<q-s).
\end{equation}
Modulo $z^q-1$ we can replace any exponent by its residue. To reduce further modulo $\Phi_q$, subtract $\Phi_q(z)\sum_{i=0}^{s-1}u_{q-s+i}z^i$. This eliminates the final block and gives exactly \eqref{vec}. The argument is valid over $\ZZ$ and over $\FF_p$ because $z$ is a unit modulo $\Phi_q$.

Thus \eqref{slope} holds precisely when this vector is zero over $\ZZ$. Its reduction modulo $p$ tests the necessary condition \eqref{power}.

\begin{lemma}\label{cut}
Fix a power $q_0>1$ of $p$. If $D_{p,q_0}(n,j)$ is nonzero modulo $p$ for all $0\le j\le\lfloor q_0/2\rfloor$, then \eqref{slope} is impossible at every power $q\ge q_0$ of $p$.
\end{lemma}
\begin{proof}
If \eqref{slope} holds at $q\ge q_0$, then \eqref{power} implies divisibility modulo $p$ by
$(z-1)^{q_0-q_0/p}=\Phi_{q_0}(z)$. Modulo this last polynomial $z^{q_0}=1$. Reduce the exponent $j$ modulo $q_0$, and change its sign if necessary by symmetry. The vector at this reduced exponent must be zero modulo $p$, a contradiction.
\end{proof}

\noindent\textbf{Example.}
For A1 with $n=10$, take $p=2$, $q=4$ and $j=1$. Grouping terms by $x+y$ modulo 4 gives $(u_0,u_1,u_2,u_3)=(84,92,82,92)$. Thus $D_{2,4}(10,1)=(2,0)$. This excludes the zero at order 4, although this vector vanishes modulo 2. At $q_0=32$, the coordinate indexed by $r=4$ for the same slope is 13 and survives modulo 2. The cutoff test requires such a coordinate for every slope.

\subsection{Primes at least seven}
Return to the family parameters $a,b$ in $k=an+b$, with $n\ge10$. For nonnegative integers $r,s$ use the moments
\[
        M_{rs}(n)=\sum_{x,y} c_n(x,y)x^r y^s,\qquad 0^0=1.
\]
Odd exponents give zero, and $M_{rs}=M_{sr}$. Each moment is a polynomial in $n$ of degree at most $r+s+1$. Indeed the central matrix contributes a constant. An intermediate row of index $i$ contributes a polynomial of degree at most $r+s$ in $i$. Summing from $m+1$ to $n$ raises the degree by at most one, by the finite difference formula for binomial coefficients. Each end term is a constant times a power of $n+\ell$ times a fixed power of the other coordinate.

For $p\mid k$ and $p\ge7$, we have $n=-b/a$ in $\FF_p$. In all moments below substitute this rational number in the moment polynomial. Use the abbreviations
\[
\begin{array}{rrrrrrrr}
       A & B & C & D & E & F & G & H\\ \hline
       M_{20}&M_{40}&M_{22}&M_{60}&M_{42}&M_{80}&M_{62}&M_{44}
\end{array}
\]
and put
\[
        L=B-3C,\quad J=F-28G+35H,\quad K=B(15E-D)-6CD .
\]
The moment calculation below verifies that $A\ne0$ modulo 7 and that, for $p\ge11$, no pair in the following list vanishes simultaneously modulo $p$.
\begin{equation}\label{pairs}
                    (L,J),\quad(A,B),\quad(A,K),\quad(A,L).
\end{equation}

Suppose \eqref{slope} holds and put $w=j^2$ in $\FF_p$. For $p\ge11$ substitute $z=\exp(t)$ truncated after degree 8 in \eqref{power}, working modulo $t^9$. All denominators through $8!$ are units. Since $q-q/p\ge10$, the resulting expression is zero. The identity $z^e=\exp(et)$ to this precision holds for every integer $e$, including negative exponents, by multiplication of the truncated series. The coefficient of $t^d$ times $d!$ is $\sum c_n(x,y)(x+jy)^d$. For $d=2,4,6,8$ this gives
\begin{align*}
  A(1+w)&=0,\\
  B(1+w^2)+6Cw&=0,\\
  (1+w)\big[D(1+w^2)+(15E-D)w\big]&=0,\\
  F(1+w^4)+28G(w+w^3)+70Hw^2&=0.
\end{align*}
For $p=7$ use only $d=2$, valid since $q-q/p\ge6$. Then $A\ne0$ forces $w=-1$, which is not a square modulo 7.

If $p\ge11$ and $A\ne0$, then $w=-1$. The second and fourth equations give $2L=2J=0$, contrary to \eqref{pairs}. If $A=0$, then $B\ne0$ and $L\ne0$. The second equation excludes $w=0$ by $B\ne0$ and $w=-1$ by $L\ne0$. Dividing the third equation by $1+w$ leaves two homogeneous linear equations in $1+w^2$ and $w$. Since $w\ne0$, their determinant $K$ vanishes. This contradicts \eqref{pairs} and finishes the large-prime argument.

\noindent\textbf{The moment calculation.}
For a moment of degree at most $l=r+s+1$, set $x=-b/a$. With $\Delta f(u)=f(u+1)-f(u)$ use
\[
           M_{rs}(x)=\sum_{h=0}^l\binom{x-11}{h}\Delta^h M_{rs}(11).
\]
The right side agrees with the polynomial at the $l+1$ consecutive integers beginning at 11, by the binomial identity for successive differences. This proves the formula. Here $l\le9$, so the denominators have prime factors at most 7. For $A$ we have $l\le3$, and the denominator is prime to 7. Thus the substitutions in the preceding argument are valid.

Let $g(U,V)$ be the gcd of the reduced numerators of two rational numbers, with every factor $2,3,5,7$ removed. The four entries in the last column are the values of $g$ on the pairs in \eqref{pairs}, in the indicated order.
\begin{center}
\small
\begin{tabular}{@{}crrc@{\qquad}crrc@{}}
\toprule
 & $A$ & $A\bmod7$ & Four gcds & & $A$ & $A\bmod7$ & Four gcds\\
\midrule
U0&$-262$&4&$(1,1,1,1)$&A3&$728057/54$&3&$(1,1,1,1)$\\
V0&$-1789/32$&6&$(1,1,1,1)$&C4&$404969/32$&3&$(1,1,1,1)$\\
A1&$655033/54$&3&$(1,1,1,1)$&C5&$8935091/864$&6&$(1,1,1,1)$\\
B2&$17384$&3&$(1,1,1,1)$&C6&$7980691/864$&4&$(1,1,1,1)$\\
\bottomrule
\end{tabular}
\end{center}
For example, U0 gives $L=-32794$, $J=-135510434$ and $K=-37360442476$. All entries are reproduced by \texttt{large} in the program.

\subsection{The primes 2, 3 and 5}
Fix $p=2,3,5$ and use $q_0=32,9,25$, respectively. In each calculation consider only $n$ for which $p\mid an+b$. Let
\[
                       T_n(z)=\sum_{i=-n}^n z^i .
\]
With $d=0$ or 1 as above, $Q_n$ equals the following sum up to a fixed correction on $|x|,|y|\le m$ and the end terms.
\[
                     T_n(X)T_d(Y)+T_d(X)T_n(Y).
\]
Indeed the correction replaces the coefficients in the central square by the matrix. Outside this square at most one of the two strips contributes. In each end term the moving coordinate is $\pm(n+\ell)$.

For $q$ a power of $p$, reducing exponents modulo $q$ makes all end terms periodic in $n$ with period $q$. Increasing $n$ by $q$ adds two full blocks of length $q$ to each $T_n$. At $X=\zeta$, $Y=\zeta^j$ with $0<j<q$, both added blocks sum to zero in either variable. Thus $D_{p,q}(n,j)$ is unchanged. At $j=0$ only the $Y$ sum changes, adding $2qT_d(\zeta)$. This proves
\[
        D_{p,q}(n+tq,0)=U+tV,\quad
        U=D_{p,q}(n,0),\quad V=D_{p,q}(n+q,0)-U .
\]
Here equality of evaluations gives equality of remainder vectors since their degree is less than $\deg\Phi_q$. The increment is zero modulo $p$ by the factor $2q$. Thus at the cutoff all the modular tests, including $j=0$, depend only on $n\bmod q_0$.

The following finite calculations use the vectors in \eqref{vec}. They are given explicitly to specify the scope of the computer assistance. For each family and each $p=2,3,5$, take the cutoff $q_0$ specified above. In both steps omit $n$ unless $p\mid an+b$.

\smallskip
\noindent\textbf{Step 1.} For $10\le n<10+q_0$ and $0\le j\le\lfloor q_0/2\rfloor$, verify that $D_{p,q_0}(n,j)$ has an entry nonzero modulo $p$. By Lemma~\ref{cut} and the preceding periodicity this excludes every $q\ge q_0$ for all admissible $n$.

\smallskip
\noindent\textbf{Step 2.} For each power $p\le q<q_0$, use $10\le n<10+q$. For $1\le j\le\lfloor q/2\rfloor$, verify that $D_{p,q}(n,j)$ is nonzero over $\ZZ$. For $j=0$ test that $U+tV$ never vanishes for an integer $t\ge0$. If $V=0$ check $U\ne0$. Otherwise a coordinate with $V_i\ne0$ gives the sole candidate $t=-U_i/V_i$, to be tested for integrality, sign and agreement in every coordinate.

For example, A1 with $p=2$, $n=10$, $q=4$ and $j=0$ gives $U=(30,0)$ and $V=(8,0)$. The candidate is $-30/8$, so every $n=10+4t$ with $t\ge0$ passes this axial test.

The entries below count the modular, nonaxial integer and axial tests, in that order. All pass. A dash means the prime never divides the area in that row.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Families & $p=2$ & $p=3$ & $p=5$\\\midrule
U0 & $(544,170,30)$ & $(15,1,1)$ & $(65,2,1)$\\
V0 & --- & $(15,1,1)$ & $(65,2,1)$\\
A1, A3 (each) & $(544,170,30)$ & --- & $(65,2,1)$\\
B2 & $(544,170,30)$ & $(45,3,3)$ & $(65,2,1)$\\
C4 & --- & $(45,3,3)$ & $(65,2,1)$\\
C5, C6 (each) & --- & --- & $(65,2,1)$\\
\bottomrule
\end{tabular}
\end{center}
For example, U0 at $p=2$ requires $32\cdot17=544$ modular tests. The four smaller orders give $(2^2+4^2+8^2+16^2)/2=170$ nonaxial tests and $2+4+8+16=30$ axial tests.

\subsection{The remaining 106 levels}\label{fixed}
Translating each of the eight families by all integer vectors gives its area as a level. Thus each family satisfies the hypotheses of Proposition~\ref{common} with $N=k$ and $A_p=1$. For each remaining $k$ we specify $Q$ by a list of words. At $(x,y)$ take the entry in position $\min(|x|,|y|)$ of word $\max(|x|,|y|)$, counting both from zero. Missing entries and words give zero, and the letters \texttt{a} and \texttt{b} retain their meanings. For a step $v\in\ZZ^2$ put
\begin{equation}\label{step}
                M=(Z^v+Z^{-v}-1)Q .
\end{equation}
The coefficient at $u$ is $c(u-v)+c(u+v)-c(u)$. In particular, $M=Q$ if $v=(0,0)$. The symmetry of $Q$ makes it a common factor for all orientations.

For $k=255$ and $342$ the respective steps are $(1,0)$ and $(2,0)$. The two lists, in this order, are
\begin{center}
\footnotesize\ttfamily
a 00 210 2100 11110 001100 0011111 00012100 000121001 0001100122 00000001111\\
2 11 111 1111 00011 000112 0001122 00011222 000112222 0000111111 00000111111
\end{center}
For example, at $k=342$ the second list has 212 coefficients equal to 1 and 65 equal to 2. Thus $Q(1,1)=212+2\cdot65=342$. At the origin the coefficient of $M$ is $1+1-2=0$, since word 2 begins with \texttt{1}. At $(1,0)$ it is $1+1-1=1$. Here the two shifted terms are the first entries of words 1 and 3.

For the other $104$ values take $v=(1,1)$ in \eqref{step}. In the following table, $z$ is the sum with the bracketed word omitted and $h$ is the increment. Replace the bracketed word by $t$ copies. The sum of the coefficients increases by $4+8=12$ for each copy of \texttt{11} and by $4+8+8=20$ for each copy of \texttt{111}, since these words and all the subsequent nonzero entries lie strictly before the diagonal. This gives $k=z+ht$. The ranges include both endpoints.
\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.26}
\begin{tabular}{@{}rrll@{}}
\toprule
$z$ & $h$ & Words defining $Q$ & Values of $t$\\
\midrule
115 & 12 & \texttt{a 1 011 1111 111 [11] 211 211 01} & 2--17 \\
131 & 12 & \texttt{a 1 011 1111 111 [11] 111 2111 111} & 1--15 \\
135 & 12 & \texttt{a 1 011 1111 111 11 1 [11] 211 211 11} & 2--3, 5--6, 8--9, 11--12, 14--15, 17--18 \\
114 & 12 & \texttt{2 21 11 1 11 11 21 11 11 21 [11] 1} & 2--3, 8--11, 16--18 \\
114 & 12 & \texttt{2 21 11 1 1 [11] 21 11 21 211 11} & 4--7, 12--15, 20--23 \\
134 & 12 & \texttt{2 21 11 1 0 11 211 2211 211 [11] 1} & 1--2, 4--17 \\
86 & 12 & \texttt{2 21 11 0 1 [11] 211 211 01} & 7 \\
82 & 12 & \texttt{2 11 1 1 11 211 211 [11] 1} & 5--6, 11--13, 20--22 \\
82 & 12 & \texttt{2 11 11 1 [11] 211 211 01} & 7--10, 15--18 \\
94 & 12 & \texttt{2 21 11 1 1 01 211 211 [11] 1} & 13, 18 \\
127 & 20 & \texttt{a 1 011 1111 [111] 01 1 111 1211 111} & 1, 10 \\
119 & 20 & \texttt{a 1 011 1111 [111] 11 11 211 211 01} & 5 \\
131 & 20 & \texttt{a 0 011 1111 [111] 11 11 111 2111 111} & 8 \\
123 & 20 & \texttt{a 1 011 1111 [111] 11 111 2111 111} & 3 \\
\bottomrule
\end{tabular}
\end{center}

For example, the first row at $t=2$ gives $k=139$ and the words
\begin{center}
\small\ttfamily
a 1 011 1111 111 11 11 211 211 01
\end{center}

The $104$ values of $z+ht$ are distinct. Together with $255$ and $342$ they give exactly the six progressions above. For each of these $106$ levels we check that all coefficients of $M$ are 0 or 1 and that the traversal by shared edges reaches all $k$ cells. For every prime divisor $p$ of $k$, we proceed as follows.

Start with $q=p$. Form the vectors \eqref{vec} for all $0\le j\le\lfloor q/2\rfloor$. If each vector is nonzero modulo $p$, take $q_0=q$ and apply Lemma~\ref{cut}. Otherwise check that every vector is nonzero over $\ZZ$, multiply $q$ by $p$ and repeat. The table counts the pairs $(k,p)$ by the first successful cutoff.
\begin{center}
\small
\begin{tabular}{@{}l|rrr|rr|r|rr|r@{}}
$p$ &2&2&2&3&3&5&7&7&$\ge11$\\
$q_0$ &16&32&64&9&27&25&7&49&$p$\\
Pairs &44&11&2&30&10&20&12&3&101
\end{tabular}
\end{center}

At the successful cutoffs we check $5\,539$ vectors modulo $p$. At the smaller orders we check $923$ vectors over $\ZZ$. All pass.

\begin{proof}[Completion of the proof of Theorem~\ref{eventual}]
The data in \texttt{families.py} give a connected polyomino of $k$ cells for every $k\ge136$ by the eight families and the six finite progressions. In each case the common factor has value $k$ at $(1,1)$ and the preceding tests exclude all its zeros in $\mup^2$ for every $p\mid k$. The integer translates realize level $k$. Proposition~\ref{common} gives $\tf(P)=k\ZZp$, and the lower bound $s(k)\ge k$ gives equality.
\end{proof}
\FloatBarrier

\section{Area Bounds for the Smaller Levels}\label{sec:small}
For the bound $4k$, Theorem~\ref{main} leaves only $2,3,4,6,8$. For the bound $2k$ we shall use $k$ cells whenever one of our constructions attains equality. For many remaining odd levels we multiply a signed polynomial by $1+X$ to obtain a connected tile of area $2k$.

\subsection{The levels 2 and 3}
Chida et al.~\cite[Theorem 3.9]{Chida} proved that the smallest polyomino admitting a double tiling but no single tiling has seven cells. Thus $s(2)=7$. To obtain $s(3)\le10$, let $I$ be the ten-cell polyomino with cell set
\[
        \{(x,1):0\le x\le5\}\ \cup\ \big(\{0,5\}\times\{0,2\}\big)
\]
and let $J$ be its transpose. The middle row joins the two end columns. These are the only grid orientations up to translation. Use the residue $5x+3y\bmod30$. Place $I$ at residues $0,2,3,18,22$ and $J$ at residues $4,12,27,29$. Adding the nine counts in \eqref{rescount} gives 3 at each of the 30 residues.

It suffices to exclude a double tiling, since a single tiling could be doubled. By Lemma~\ref{geometry}, a double tiling would give one on the grid. After a rigid motion we may prescribe one copy of $I$ at its stated position. We keep only the copies meeting the set of sites
\[
              W=\big([-4,8]\times[-5,7]\big)\cap\ZZ^2 .
\]
These copies still cover every site of $W$ twice and every site outside $W$ at most twice. The possible placements are all the distinct sets
\[
              E+w-v\qquad(E\in\{I,J\},\ w\in W,\ v\in E).
\]
There are $18\cdot15=270$ translates of $I$ meeting $W$. Indeed, there are 18 possible horizontal offsets and 15 vertical offsets. Each bounding rectangle meeting $W$ has a corner in $W$, and all four corners are occupied. The transposed orientation gives 270 more placements.

For completeness, we describe the finite search in \texttt{local.py}. Start with the prescribed copy. At each stage a site is saturated if it has been covered twice. Disallow all placements meeting a saturated site, including those outside $W$. If every site of $W$ is saturated we have an extension. Otherwise choose an unsaturated site of $W$ with the fewest available placements through it. If there are none this branch fails. Try the available placements in order. In a branch using one of them, exclude the earlier ones in this list and keep all previous exclusions. A second copy of the chosen placement is allowed if it meets no saturated site after the first is added.

Any completion has a first member of this list among the placements it still uses. It therefore survives in the corresponding branch. The sum of the deficits at the sites of $W$ strictly decreases in each branch. The search visits $530\,587$ nodes, reaches depth 45 beyond the prescribed copy and finds no extension. This proves $\ta(I)=3$.

\subsection{Zeros at small orders}\label{filters}
Some of the next cell sets admit a $k$-fold tiling with $Q(1,1)>k$. We can then afford zeros of $Q$ in $\mup^2$ provided the product $A_p$ in Proposition~\ref{common} has sufficiently small value at $(1,1)$.

Here is the precise test used in \texttt{smaller.py}. For each $p\mid k$ form the vectors \eqref{vec}, starting at $q=p$ and increasing $q$ by a factor of $p$ until the test of Lemma~\ref{cut} succeeds. This occurs with $q\le512$ in every application in this section. For each zero integer vector at a smaller order, the corresponding pair in \eqref{slope} is a zero of $Q$. All other zeros are obtained by signed coordinate permutations and by raising both coordinates to a common power prime to $p$.

The product $A_p$ need not have the symmetries of $Q$. For each signed permutation $(e,f)$ of $(1,j)$ we check that at least one factor $G_m(X^aY^b)$ of $A_p$ satisfies
\begin{equation}\label{filter}
                ae+bf\not\equiv0\pmod q,\qquad m(ae+bf)\equiv0\pmod q .
\end{equation}
These congruences say exactly that the argument of the geometric sum is a nontrivial $m$th root of unity. They are preserved under the common powering. Thus the test covers all zeros. For $A_p=1$ it requires that there be none.

For $i,j\ge0$ let $\mathcal O(i,j)$ denote the orbit of $(i,j)$ under signed coordinate permutations, and put $L_r=\bigcup_{i=1}^r\mathcal O(i,0)$. For $k=4,6,8$ take the following cell sets $D$, with $Q=M_D$. In the third column we specify the translation vectors $(x,y)$.
\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\toprule
$k$ & $D$ & Translations & $A_2$\\
\midrule
4 & $L_3\cup\mathcal O(1,1)$ & $(x,y)\in2\ZZ^2$ & $(1+X)(1+Y)$\\
6 & $L_5\cup\mathcal O(1,1)$ & $x+y\equiv0\pmod4$ & $(1+X)(1+X^2)$\\
8 & $\mathcal O(1,0)\cup\mathcal O(1,1)\cup\mathcal O(2,1)$
  & $x+y\equiv0,1\pmod4$ & $1+X^2$\\
\bottomrule
\end{tabular}
\end{center}
The three areas are $16,24,16$, respectively. The orbits of $(1,0)$ and $(1,1)$ form a connected ring. Every other cell belongs to an axial segment attached to the ring or shares an edge with the ring. The residue counts in \eqref{rescount} are constant and equal to $k$.

For $p=2$, a cutoff of 16 works in each case. Below it the pairs $(q,j)$ giving zero integer vectors are, respectively,
\[
            \{(2,0),(2,1)\},\quad
            \{(2,1),(4,1)\},\quad
            \{(4,1)\}.
\]
For $k=6$ and $p=3$ the cutoff is 9 and there is no zero at order 3, so take $A_3=1$. For example, in the second row at order 4 the first coordinate has order 4 even after an interchange, and $1+X^2$ vanishes. In each row \eqref{filter} holds for the listed zeros and $N/A_2(1,1)=k$. Proposition~\ref{common} proves that the minimum is $k$.

\subsection{A 21-cell example for level 7}\label{seven}
The construction in Table~\ref{smalltab} uses 28 cells for level 7. We can reduce the area to 21. Delete the four corners of the square $\{-2,\ldots,2\}^2$. The remaining 21 cells form a connected set $D$. The counts of $x+y$ in residues $0,1,2$ modulo 3 on the square are $9,8,8$ and the counts on the four corners are $2,1,1$. Hence the lattice $x+y\equiv0\pmod3$ gives a seven-fold tiling.

Put $Q=M_D$. With $u=X+X^{-1}-2$ and $v=Y+Y^{-1}-2$ we have
\[
 Q=(5+5u+u^2)(5+5v+v^2)-(2+4u+u^2)(2+4v+v^2).
\]
Indeed, the first product counts the square and the second counts its corners. The coefficient of $u+v$ is $25-8=17$. At a zero in $\mu_{7^\infty}^2$, condition \eqref{power} would force $17(1+j^2)=0$ modulo 7, since $\varphi(q)\ge6$. This is impossible. The symmetry of $D$ and Proposition~\ref{common} give $\tf(P)=7\ZZp$ for the corresponding polyomino $P$. Thus $s(7)\le21$.

\subsection{Further equalities below 136}\label{eqbelow}
Let $\mathcal E$ be the following set of 80 integers, with step 4 in the first two progressions,
\begin{align*}
\mathcal E={}&\{9,13,\ldots,97\}\cup\{24,28,\ldots,100\}
           \cup\{67,71,94,95,98\}\\
 &{}\cup\big(\{101,102,\ldots,135\}\setminus\{115,123,135\}\big).
\end{align*}
We claim that $s(k)=k$ for all $k\in\mathcal E$. For the 17 integers from 101 to 135 congruent to 0 or 1 modulo 4, use U0 and V0, respectively. All the corresponding parameters $n$ are at least 10.

For 33 further values use the word convention of Section~\ref{fixed}, with $v=(0,0)$ in \eqref{step}. Append the indicated number of copies of the one-letter word \texttt{1} to the initial list.
\begin{center}
\small
\begin{tabular}{@{}llc@{}}
\toprule
Values of $k$ & Initial list & Copies appended\\
\midrule
$9,13,\ldots,41$ except 25 & \texttt{1} & $(k-1)/4$\\
$45,49,\ldots,97$ & \texttt{1 11 101 1111} & $(k-41)/4$\\
$60,64,\ldots,100$ & \texttt{0 01 111 010 1111} & $(k-56)/4$\\
\bottomrule
\end{tabular}
\end{center}

Table~\ref{exwords} specifies the last 30 values. Each half gives $k$, the step $v$ in \eqref{step} and the list defining $Q$. For instance, the list for $k=25$ has one central cell, the eight cells with $\max(|x|,|y|)=1$, and two orbits of eight cells each.
\begin{table}[htbp]
\centering
\caption{Thirty further constructions of area $k$.}\label{exwords}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rcl@{\qquad}rcl@{}}
\toprule
 $k$& $v$& Words & $k$& $v$ & Words\\
\midrule
24 & $(0,0)$ & \texttt{0 11 1 11} & 102 & $(1,1)$ & \texttt{2 21 11 1 11 211 211 11}\\
25 & $(0,0)$ & \texttt{1 11 01 01} & 103 & $(1,1)$ & \texttt{a a 011 1122 01121 00111}\\
28 & $(0,0)$ & \texttt{0 11 11 01} & 106 & $(1,1)$ & \texttt{2 21 11 0 1 111 1211 111}\\
32 & $(0,0)$ & \texttt{0 11 011 0011} & 107 & $(1,1)$ & \texttt{a 0 011 1122 01121 00111}\\
36 & $(0,0)$ & \texttt{0 11 011 011} & 110 & $(3,3)$ & \texttt{2 2 21 1111 1001 1011 1111}\\
40 & $(0,0)$ & \texttt{0 11 111 101 1} & 111 & $(1,1)$ & \texttt{a a 011 1122 01121 00111 0001}\\
44 & $(0,0)$ & \texttt{0 11 111 0011 001} & 114 & $(3,3)$ & \texttt{2 2 21 2111 1001 1011 1111}\\
48 & $(0,0)$ & \texttt{0 11 111 011 001} & 118 & $(1,1)$ & \texttt{2 11 11 1 11 211 1211 111}\\
52 & $(0,0)$ & \texttt{0 11 111 101 011} & 119 & $(1,1)$ & \texttt{a 0 012 1122 01121 00111 0001}\\
56 & $(0,0)$ & \texttt{0 11 111 111 101} & 122 & $(1,1)$ & \texttt{2 21 11 1 11 211 1211 111}\\
67 & $(1,1)$ & \texttt{a a 011 1121 1111} & 126 & $(1,1)$ & \texttt{2 21 11 0 0 101 1211 2111 111}\\
71 & $(1,1)$ & \texttt{a 0 011 1121 1111} & 127 & $(1,1)$ & \texttt{a a 011 1122 01122 001111 00011}\\
94 & $(1,1)$ & \texttt{2 11 11 1 11 211 211 01} & 130 & $(1,1)$ & \texttt{2 21 11 1 11 11 21 21 11 21 11 1}\\
95 & $(1,1)$ & \texttt{a 0 011 1122 11111 0011} & 131 & $(1,1)$ & \texttt{a 0 011 1122 01122 001111 00011}\\
98 & $(3,0)$ & \texttt{2 21 21 1111 11111 1001} & 134 & $(3,3)$ & \texttt{2 2 21 2111 1101 10011 1111 101}\\
\bottomrule
\end{tabular}
\end{table}

The calculations for these $33+30$ lists are the same as in Section~\ref{fixed}. They verify the zero-one coefficients of $M$, the connected support of size $k$ and the absence of zeros of $Q$ in $\mup^2$ for every $p\mid k$. The integer translates and Proposition~\ref{common} prove the claim.

\subsection{Constructions of area twice or three times the level}
There are 46 integers $k$ with $11\le k<136$ outside $\mathcal E$. Table~\ref{orbits} specifies a set $S$ for each of them. Each two-digit entry $ij$ denotes the orbit $\mathcal O(i,j)$. In the left half of the table take the union of the indicated orbits. In the right half start with
\[
 \{(x,y)\in\ZZ^2:0<\max(|x|,|y|)\le r,\quad
                 x+y\text{ odd if }k\text{ is odd}\}
\]
and delete the indicated orbits.
\begin{table}[htbp]
\centering
\caption{Orbit representatives for the 46 values outside $\mathcal E$ from 11 through 135.}\label{orbits}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rl@{\qquad}rrl@{}}
\toprule
$k$ & Orbits included & $k$ & $r$ & Orbits deleted\\
\midrule
11 & \texttt{10 11 20 21 30 31} & 51 & 5 & \texttt{32}\\
12 & \texttt{22 30 31 32} & 54 & 6 & \texttt{11 21 31 41 42 61 62 64}\\
14 & \texttt{10 11 21 22 32} & 55 & 6 & \texttt{30 32 54 61}\\
15 & \texttt{10 11 20 21 31 41 42} & 58 & 6 & \texttt{11 21 31 41 42 62 64}\\
16 & \texttt{10 11 20 21 22 31} & 59 & 6 & \texttt{32 41 43}\\
18 & \texttt{20 22 30 31 32 33 40} & 62 & 6 & \texttt{11 21 31 42 62 64}\\
19 & \texttt{10 21 32} & 63 & 6 & \texttt{30 32 43}\\
20 & \texttt{11 20 21 31 32 42} & 66 & 6 & \texttt{11 31 42 62 64}\\
22 & \texttt{10 11 20 21 22 31 40 41} & 70 & 6 & \texttt{20 31 42 62}\\
23 & \texttt{10 21 30 41} & 74 & 6 & \texttt{20 32 42}\\
26 & \texttt{10 11 20 21 22 31 32 40 41} & 75 & 6 & \texttt{43}\\
27 & \texttt{10 21 32 41} & 78 & 6 & \texttt{20 62}\\
30 & \texttt{10 11 20 21 31 32 41 42 43} & 79 & 6 & \texttt{30}\\
31 & \texttt{10 21 30 32 41} & 82 & 7 & \texttt{10 31 32 41 42 51 52 53}\\
34 & \texttt{10 11 20 21 31 32 33 40 41 42 43} & 83 & 7 & \texttt{30 32 43 52}\\
35 & \texttt{10 21 32 41 52} & 86 & 7 & \texttt{10 31 32 41 42 51 53}\\
38 & \texttt{10 11 20 21 22 30 31 32 40 42 43 50 51} & 87 & 7 & \texttt{32 41 52}\\
39 & \texttt{10 21 30 41 43 52} & 90 & 7 & \texttt{10 31 32 42 51 71}\\
42 & \texttt{10 11 20 21 22 30 31 32 40 41 42 43 50 51} & 91 & 7 & \texttt{30 32 43}\\
43 & \texttt{10 21 32 41 43 52} & 99 & 7 & \texttt{30 43}\\
46 & \texttt{10 11 20 21 22 30 31 32 40 41 42 43 50 51 52} & 115 & 8 & \texttt{81 83 50 85}\\
47 & \texttt{10 21 30 32 41 43 52} & 123 & 8 & \texttt{81 83 50}\\
50 & \texttt{10 11 20 21 22 30 32 40 41 42 43 50 51 52 53 54} & 135 & 8 & \texttt{81}\\
\bottomrule
\end{tabular}
\end{table}

For a given $S$ use the following polynomials.
\[
\begin{array}{c|ccc}
 &Q&M&N\\ \hline
 k\text{ even} &M_S&Q&2k\\
 k\text{ odd},\ k\notin\{11,15\}& M_S-1 &(1+X)Q&k\\
 k=11,15& M_S+1& Q&3k
\end{array}
\]
The factor $Q$ is invariant under signed coordinate permutations. In the middle row $S$ consists of sites with odd coordinate sum and contains $\mathcal O(1,0)$. Consequently $S$ and $S+(1,0)$ are disjoint, and subtracting $1+X$ deletes two cells of their union. At $k=135$, for example, the square of side 17 contains 144 sites of odd coordinate sum. Removing $\mathcal O(8,1)$ leaves 136. The resulting cell set has $2\cdot136-2=270$ cells.

In the first two rows take translations with $x$ even, except that for $k=12$ use $x+y$ even and for $k=16$ use $x+y\equiv0,1\pmod4$. For $k=11,15$ use $x+y\equiv0\pmod3$. The program checks the cell coefficients, the indicated values of $N$, connectivity and the count $k$ at each residue in \eqref{rescount}.

For each odd prime $p\mid k$ use $A_p=1$ except for $k=15$, $p=3$, when $A_3=1+X+X^2$. For even $k$ use
\[
             A_2=\begin{cases}
                       1+X& k=12,\\
                       1+X^2& k=16,\\
                       1+XY&\text{otherwise}.
                  \end{cases}
\]
For $p=2$ we have $N=2k$ and $A_2(1,1)=2$. For $k=15$ we have $N=3k$ and $A_3(1,1)=3$. Thus \eqref{val} always holds. The tests of Section~\ref{filters} verify the remaining hypotheses of Proposition~\ref{common} for all 46 rows. Hence $\tf(P)=k\ZZp$ for each of these polyominoes.

\begin{proof}[Proof of Theorem~\ref{bounds}]
Theorem~\ref{main} and the constructions for $2,3,4,6,8$ give the upper bound $4k$. The lower bound follows from the integer translates. From 11 to 135 there are $79$ values in $\mathcal E$, $44$ others with a construction of area $2k$, and the two values $11,15$ with a construction of area $3k$. Theorem~\ref{eventual} covers all larger integers. This proves the bound $2k$ in the stated range and the asserted equalities.
\end{proof}
\FloatBarrier
\subsection{Reproduction of the finite checks}\label{sec:verify}
The supplementary directory \texttt{Verification} contains the complete inputs and the programs. Run \texttt{python3 verify.py} from that directory with Python 3.10 or later. Only the standard library is used. All calculations use integers or exact rational numbers. The last line of a successful run is \texttt{All checks passed.}

The program \texttt{linear.py} repeats the arithmetic in Section~\ref{construction}, including 560 residue cases and 748 finite field evaluations. This is a check on the hand proof. The computer-assisted part of Theorem~\ref{eventual} uses \texttt{families.py} for the eight families and the 106 additional levels. For Theorem~\ref{bounds}, \texttt{smaller.py} uses the same tests together with \eqref{filter}, and \texttt{local.py} checks the 30 residues and the obstruction to a double tiling. The input data are in these files. No search for suitable tiles has to be repeated.

The entire verification took 10.4 seconds of elapsed time, including startup, with CPython 3.12.16 on Debian GNU/Linux 13, x86-64, with an AMD EPYC 9V74 processor and 9.7 GiB of visible memory. As an additional check, \texttt{python3 crosscheck.py} took 2.3 seconds on the same system. It uses the same input data and different calculations of the coefficients, moments and remainders for the eight families and 218 fixed examples. The supplement also includes a separate implementation of the local search. Neither additional program is needed for the primary verification.

\section{Ordinary Crosses}\label{ordinary}
We now prove Theorem~\ref{sharp}. For an arm length $h\ge1$ put $k=4h+1$. Taking the central cell of $C_h$ to have index $(0,0)$, write
\[
   T_h(z)=\sum_{a=-h}^{h}z^a,\qquad
   M_{C_h}(X,Y)=T_h(X)+T_h(Y)-1 .
\]
The central cell occurs in both bars and is subtracted once. Since $|C_h|=k$, translating by $\ZZ^2$ realizes level $k$. The cross has all eight square symmetries about the center of its central cell.

\begin{proof}[Proof of Theorem~\ref{sharp}]
First suppose $5\nmid k$. Since the orientations are translates, by Proposition~\ref{common} with $Q=M_{C_h}$ and $A_p=1$, it suffices to exclude zeros of $M_{C_h}$ in $\mup^2$ whenever $p\mid k$. Since $k$ is odd, either $p\ge7$ or $p=3$.

Suppose $p\ge7$ and put $l=2h+1$. Summing the coefficients of $v_i$ in $T_h(z)=1+\sum_{i=1}^h(2+v_i)$ gives
\[
       T_h(z)=l+\frac{l(l^2-1)}{24}u+
                     \frac{l(l^2-1)(l^2-9)}{1920}u^2+O(u^3).
\]
Indeed the two coefficients are $\sum_{i=1}^h i^2$ and $\sum_{i=1}^h i^2(i^2-1)/12$, respectively. Since $2l=k+1$, we have $l=1/2$ in $\FF_p$. Hence the coefficients in \eqref{quadratic}, with constant term $k$, are
\[
                  A=-1/64,\qquad C=7/4096,\qquad D=0.
\]
Both $A$ and $2C-D+A/6=5/6144$ are nonzero modulo $p$. The proof of Lemma~\ref{tests}(i) applies to this expansion and excludes the zero.

Suppose $p=3$. Then $h=3s+2$ for an integer $s\ge0$. By symmetry we may take $x$ of order $q=3^a>1$ and $y$ of order dividing $q$. Suppose
\begin{equation}\label{sharpzero}
                          T_h(x)+T_h(y)=1.
\end{equation}
If $y$ has order $q$, the automorphism carrying $x$ to $y$ induces an automorphism of the real cyclotomic field $\QQ(x+x^{-1})$. The Galois group of this field has odd order $\varphi(q)/2=3^{a-1}$. The automorphism sends $T_h(x)$ to $1-T_h(x)$ and hence interchanges the two summands of \eqref{sharpzero}. Since it has odd order, $T_h(x)=1/2$. This is impossible since a sum of roots of unity is an algebraic integer.

If the order of $y$ is smaller, then $y$ is a power of $x^3$, so \eqref{sharpzero} gives $T_h(x)\in\QQ(x^3)$. For $a\ge2$ we have
\[
        [\QQ(x):\QQ(x^3)]=\varphi(3^a)/\varphi(3^{a-1})=3 .
\]
Thus $1,x,x^2$ are linearly independent over $\QQ(x^3)$. Grouping the exponents in $T_h(x)$ modulo 3, the coefficient of $x$ must be zero. The exponents congruent to 1 run from $-3s-2$ to $3s+1$ in steps of 3. Thus
\[
                       \sum_{i=-s-1}^{s}(x^3)^i=0.
\]
It follows that $3^{a-1}\mid 2s+2$, and hence $q\mid3(s+1)=h+1$. The last divisibility also holds for $a=1$.

If $w\ne1$ and $w^{h+1}=1$, the two sums over $-h,\ldots,0$ and $0,\ldots,h$ both vanish. Subtracting the twice-counted term gives $T_h(w)=-1$. Hence $T_h(x)=-1$, whereas $T_h(y)$ is either $-1$ or $2h+1$. Neither is 2, contradicting \eqref{sharpzero}. This proves $\tf(C_h)=k\ZZp$. Since $k\le s(k)\le |C_h|=k$, we have equality.

Finally suppose $5\mid k$. Then $h\equiv1\pmod5$. Color the cell $(x,y)$ by $x+2y$ modulo 5. The central cell and the first cell on each arm represent the five colors once each. Every further group of five consecutive cells on one arm also represents them once each. Thus every color appears $k/5$ times. Translating by the lattice $x+2y\equiv0\pmod5$ gives a $(k/5)$-fold tiling.
\end{proof}

\section{Concluding Remarks}\label{sec:end}
\subsection{Bounds at the remaining levels}
Table~\ref{intervals} records the bounds for the 52 values of $k$ for which our calculations have not determined $s(k)$. The columns $L$ and $U$ give $L\le s(k)\le U$. Every upper bound follows from Sections~\ref{construction} and~\ref{sec:small}. For $k=5,10$ use Theorem~\ref{main}, and for $k=7$ use the 21-cell example in Section~\ref{seven}. The other upper bounds are the areas of the constructions in Section~\ref{sec:small}.

For every integer $k\ge4$ that does not appear in Table~\ref{intervals}, we have $s(k)=k$. Below 136, these integers are precisely the 80 elements of $\mathcal E$ in Section~\ref{eqbelow}. Theorem~\ref{eventual} covers all $k\ge136$. Furthermore, $s(2)=7$ and $s(3)=10$.

\begin{table}[htbp]
\centering
\captionsetup{justification=centering}
\caption[Bounds for the 52 remaining values.]{Bounds for the 52 remaining values.\\
A dagger marks a lower bound whose proof we omit for brevity.}\label{intervals}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrr@{\qquad}rrr@{\qquad}rrr@{\qquad}rrr@{}}
\toprule
 $k$ & $L$ & $U$ & $k$ & $L$ & $U$ & $k$ & $L$ & $U$ & $k$ & $L$ & $U$\\
\cmidrule{1-3}\cmidrule{4-6}\cmidrule{7-9}\cmidrule{10-12}
4 & $11^{\dagger}$ & 16 & 20 & $21^{\dagger}$ & 40 & 46 & 46 & 92 & 75 & 75 & 150\\
5 & $11^{\dagger}$ & 20 & 22 & 22 & 44 & 47 & 47 & 94 & 78 & 78 & 156\\
6 & $11^{\dagger}$ & 24 & 23 & 23 & 46 & 50 & 50 & 100 & 79 & 79 & 158\\
7 & $13^{\dagger}$ & 21 & 26 & 26 & 52 & 51 & 51 & 102 & 82 & 82 & 164\\
8 & $13^{\dagger}$ & 16 & 27 & 27 & 54 & 54 & 54 & 108 & 83 & 83 & 166\\
10 & $17^{\dagger}$ & 40 & 30 & 30 & 60 & 55 & 55 & 110 & 86 & 86 & 172\\
11 & $17^{\dagger}$ & 33 & 31 & 31 & 62 & 58 & 58 & 116 & 87 & 87 & 174\\
12 & $17^{\dagger}$ & 24 & 34 & 34 & 68 & 59 & 59 & 118 & 90 & 90 & 180\\
14 & $17^{\dagger}$ & 28 & 35 & 35 & 70 & 62 & 62 & 124 & 91 & 91 & 182\\
15 & $17^{\dagger}$ & 45 & 38 & 38 & 76 & 63 & 63 & 126 & 99 & 99 & 198\\
16 & $17^{\dagger}$ & 32 & 39 & 39 & 78 & 66 & 66 & 132 & 115 & 115 & 230\\
18 & $19^{\dagger}$ & 36 & 42 & 42 & 84 & 70 & 70 & 140 & 123 & 123 & 246\\
19 & 19 & 38 & 43 & 43 & 86 & 74 & 74 & 148 & 135 & 135 & 270\\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
The lower bound $L=k$ follows from the integer translates. A separate enumeration of small polyominoes yields $s(3)=10$ and the 13 stronger lower bounds marked by a dagger. It also excludes area 18 for $k=10,11,12,14,15,16$, although 18 lies inside each of these six intervals. For brevity, we omit the proofs of these enumeration results. The supplementary directory \texttt{Enumeration} gives the programs, input data, commands, counts and timings for these calculations. None of the four theorems uses the enumeration.
\FloatBarrier
\subsection{Questions}

Let $K$ be the least integer such that $s(k)=k$ for every $k\ge K$. We have $K\le136$. The lower bound $s(20)\ge21$ in Table~\ref{intervals} gives $K\ge21$. 

\medskip\noindent\textbf{Problem 1.} Determine $K$. In particular, is $K\le100$?

\smallskip
By Theorems~\ref{eventual} and~\ref{bounds}, the latter question is equivalent to asking whether $s(k)=k$ for all three values $115,123,135$. Our constructions at these levels have $2k$ cells. The gaps in the families in Section~\ref{sec:large} give no obstruction to equality for a different construction.

\medskip\noindent\textbf{Problem 2.} Is $s(15)\le30$?

\smallskip
The construction in Table~\ref{orbits} gives $s(15)\le45$. An affirmative answer would yield $s(k)\le2k$ for every $k\ge12$.

\medskip\noindent\textbf{Problem 3.} For every sufficiently large $k$, is there a simply connected polyomino of $k$ cells with minimum tile-fold number $k$?

\smallskip
Theorem~\ref{sharp} gives such examples when $k\equiv1\pmod4$ and $5\nmid k$. The connectivity test used in Sections~\ref{sec:large} and~\ref{sec:small} allows holes.

\clearpage
\section*{AI-Use Statement}
The authors designed the overall reduction strategy and proofs and developed the direction for finding the constructions. ChatGPT was used to search for the optimal constructions, check the verification program, polish some statements, and draft the manuscript. The authors are completely responsible for the content of the paper.

\end{document}